\documentclass[11pt,a4paper]{article}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[margin=28mm,top=25mm,bottom=26mm]{geometry}
\usepackage{xcolor,needspace}
\definecolor{ink}{HTML}{194560}
\usepackage[unicode,colorlinks,linkcolor=ink,citecolor=ink,urlcolor=ink,
pdftitle={Small prime factors and parity at a prescribed sieve level},
pdfauthor={Brice Pouly}]{hyperref}
\allowdisplaybreaks[1]
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\numberwithin{equation}{section}
\newcommand{\ind}{\mathbf 1}
\newcommand{\R}{\mathbb R}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\eps}{\varepsilon}
\newcommand{\subsect}[1]{\par\Needspace{3.5\baselineskip}\medskip\noindent\textbf{#1.}\enspace}
\newcommand{\arp}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\texttt{\detokenize{#1}}}}
\newcommand{\abs}[1]{\left|#1\right|}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\ov}{\overline}
\newcommand{\E}{\mathbb E}
\newcommand{\cB}{\mathcal B}
\newcommand{\cD}{\mathcal D}
\newcommand{\norm}[1]{\left\lVert #1\right\rVert}
\newcommand{\Prob}{\mathbb P}
\newcommand{\cP}{\mathcal P}
\newcommand{\cL}{\mathcal L}
\newcommand{\cR}{\mathcal R}
\newcommand{\cE}{\mathcal E}
\newcommand{\cA}{\mathcal A}
\newcommand{\tv}{d_{\mathrm{TV}}}
\newcommand{\ip}{\mathrm i}
\newcommand{\eph}[1]{e^{2\pi\ip #1}}
\newcommand{\ws}{\mathcal{S}}
\makeatletter
\renewcommand*\l@section{\vskip3pt\@dottedtocline{1}{0pt}{1.8em}}
\makeatother
\begin{document}
\begin{center}
{\LARGE\bfseries Small prime factors and parity\\[3pt]
at a prescribed sieve level\par}
\vspace{11pt}
{\large Brice Pouly\par}
\vspace{5pt}
{\small Research and writing with substantial assistance from OpenAI language models.\par}
\end{center}
\begin{abstract}
Let $F\in\Z[t]$ be fixed and squarefree over $\Q$, with
$\kappa\ge1$ irreducible factors. Choose $n$ in $(N,2N]$
with a law uniform modulo every $d\le D$ and giving each
integer mass at most $L/N$, where $2\le L\le\infty$.
For primes up to $y=D^{1/u}$ compare the valuations of
$F(n)$ with independent local observations.
The greatest possible total variation distance has order
\[
  \frac{s^{\kappa-1}\min(L,s)}{\sqrt u}\,
  \exp\left(2\kappa\int_0^s\frac{e^t-1}{t}\dd t-us\right),
       \qquad 2\kappa(e^s-1)=us,\quad s>0.
\]
We require $u$ sufficiently large, $\log y\ge C_F s^2$
and $N\ge D^{C_F}$. The discrepancy of the single sign
$(-1)^{\sum_{p\le y}v_p(F(n))}$ attains the same order.
One may also record the roots at the observed prime powers.
To bound the distance without a density restriction we
choose a Fourier parameter after observing the list and
then bound the error by tests of level at most $D$.
For the lower bound we modify inclusion probabilities
above $D$, using convolutions of the Dickman and Buchstab
functions to ensure positivity. We realize the changes on
the given interval with all the required congruences exact.
We also give bounds for the local data at prime arguments.
\end{abstract}
\tableofcontents
\section{How much can the small primes reveal?}\label{sec:question}

Suppose that an integer $n$ chosen from $(N,2N]$ is
exactly uniform modulo each $d\le D$. For $F(n)=n^2+1$,
the tests include all joint divisibility probabilities
\[
 \Prob(p_1^{j_1}\cdots p_h^{j_h}\mid n^2+1)
     =\prod_{i=1}^h\frac{\rho(p_i^{j_i})}{p_i^{j_i}}
            \qquad(p_1^{j_1}\cdots p_h^{j_h}\le D),
\]
where the $p_i$ are distinct and $\rho(q)$ counts the roots
of $t^2+1$ modulo $q$. How well is the list of prime
factors up to $y$ determined by these data?
The answer depends on whether a single
integer is allowed to carry a large mass. We will see a
change in the answer already at masses of order
$(\log u)/N$, where $u=\log D/\log y$.

\subsect{Observations}
Fix a nonconstant integral polynomial $F$ squarefree over
$\Q$. Let $\kappa$ be the number of its distinct irreducible
factors over $\Q$, so a nonzero constant multiplier has
no effect on $\kappa$. Write $\cR(d)$ for its set of roots modulo $d$,
and $\rho(d)$ for their number. We take $N$ sufficiently
large that $F$ has no integer zero in $(N,2N]$. Put
\begin{align*}
 Z_p(n)&=(j,n\bmod p^j),\quad j=v_p(F(n)),\\
 Z(n)&=(Z_p(n))_{p\le y},\qquad
 \lambda_y(F(n))=(-1)^{\sum_{p\le y} v_p(F(n))}.
\end{align*}
In particular there is only one possible label at $j=0$.
Under the reference law $\nu$ use independent Haar uniform
integers $n_p$ in $\Z_p$ and form $Z_p(n_p)$ in the same
way. All depths are finite almost surely.
We allow abstract laws on all finite depths with labels
in $\cR(p^j)$, whether or not a single $n$ in the given
interval realizes the list. Write $\lambda_y$ for the sign
as a function of the list. All logarithms are natural.
For example, if $F(n)=n(n+1)$ and $j>0$, the label
shows which of the two consecutive integers contains
$p^j$. The unlabelled depth alone need not distinguish
them. The order of the greatest possible error will
be the same for the two observations.
We use total variation distance
$\tv(P,Q)=\frac12\sum_x|P(x)-Q(x)|$ for discrete laws.

\subsect{The parameters}
For $u>2\kappa$ define $s=s(u)$, $I$ and $B=B_\kappa$ by
\begin{equation}\label{eq:B}
 \frac{2\kappa(e^s-1)}s=u,\qquad s>0,\qquad
 I(s)=\int_0^s\frac{e^t-1}{t}\dd t,\qquad
 B(u)=\frac{\exp(2\kappa I(s)-us)}{\sqrt u}.
\end{equation}
The left side of the equation for $s$ increases from $2\kappa$
to infinity. Taking logarithms and using
$I(s)\sim e^s/s$ gives
\begin{equation}\label{eq:as}
 \begin{split}
 s&=\log u+\log\log u-\log(2\kappa)+o(1),\\
 \log B(u)&=-u(\log u+\log\log u-1-\log(2\kappa)+o(1)).
 \end{split}
\end{equation}
We keep \eqref{eq:B} in all bounds up to constant factors.

Let $\cP(N,D,L)$ consist of probabilities $\mu$ on the
integers in $(N,2N]$, $N$ an integer, satisfying
\begin{equation}\label{eq:class}
 \mu(n)\le L/N,\qquad
 \mu(n\equiv a\bmod d)=1/d\quad
     (d\le D,\ a\bmod d).
\end{equation}
The first condition is vacuous for $L=\infty$.
Denote by $\mu_Z$ the law of $Z$ under $\mu$.

\begin{thm}\label{th:main}
There are positive constants $u_0,A,C$ depending only on $F$
such that if
\begin{equation}\label{eq:range}
 u\ge u_0,\qquad \log y\ge A s^2,\qquad
 D=y^u,\qquad N\ge D^C,\qquad 2\le L\le\infty,
\end{equation}
then
\begin{align}
 \sup_{\mu\in\cP(N,D,L)}\tv(\mu_Z,\nu)
   &\asymp_F s^{\kappa-1}\min(L,s) B(u),\label{eq:main}\\
 \sup_{\mu\in\cP(N,D,L)}
    \abs{\E_\mu\lambda_y-\E_\nu\lambda_y}
   &\asymp_F s^{\kappa-1}\min(L,s) B(u).                       \label{eq:parity}
\end{align}
In particular \eqref{eq:main} also holds if one keeps only the
valuations, or only the indicators of divisibility by the
observed primes. Both lower bounds admit strictly positive
masses.
\end{thm}

For example, set $D=N^\eta$ with $\eta>0$ sufficiently small
and fixed, and $y=\exp(\sqrt{\log N})$. Here
$u=\eta\sqrt{\log N}$. The largest discrepancy allowed by
the congruences alone is greater by a factor of order
$\log\log N$ than the one with $\mu(n)\le2/N$.

\subsect{Factors shared by several polynomials}
Let $G_1,\ldots,G_m$ be fixed nonzero integral polynomials
with nonconstant product $G$. In forming valuations the
list of distinct irreducible factors of the product matters.
In forming a product of signs only the factors with odd
multiplicity matter.

\begin{cor}\label{cor:joint}
Take $F$ to be the product of the distinct primitive
irreducible factors of $G$ of positive degree.
The estimate \eqref{eq:main} holds for the whole array
$(v_p(G_i(n)))_{p\le y,\,1\le i\le m}$. Use one common
local input $n_p$ for all entries at a given prime.
For $\prod_i\lambda_y(G_i(n))$, use \eqref{eq:parity} with
$F$ replaced throughout by the product of just those
factors with odd multiplicity in $G$. If there are none,
the discrepancy of this sign vanishes.
\end{cor}

For instance take $G_1=(t+2)^2(t^2+1)$ and
$G_2=(t^2+1)(3t+1)^3$. The joint array uses $\kappa=3$.
In the product of signs both occurrences of $t^2+1$
cancel, as does $(t+2)^2$, leaving the sign of $3t+1$.
Here one must solve the equation for $s$ again with
$\kappa=1$.

\begin{proof}[Deduction from Theorem~\ref{th:main}]
At depth $j=v_p(F(n))$, reduction modulo $p^j$ determines
the valuations of all the primitive factors. Each
valuation is at most $j$ and reduction gives it truncated
at $j$. This also works for primes dividing a resultant.
The constants and multiplicities are known. Conversely,
outside the finite set of primes dividing the contents,
the array shows whether $p\mid F(n)$. We will prove the
lower bound for these indicators even after omitting
any fixed finite set of primes. The sign assertion follows
by additivity of valuations, since constant factors change
the sign by a deterministic multiplier.
\end{proof}

\subsect{Errors at the available moduli}
For $d$ with all its prime factors at most $y$ put
$\ell(d)=s\log d/\log y$. Write $\ws(y)$ for the set of
such integers, including $1$, and $\omega(d)$ for the
number of distinct prime factors. On a given list, to reach
depth $j$ at a prime means to have depth at least $j$. Set
\begin{equation}\label{eq:level}
 \cE(\mu;D)=
 \sum_{\substack{d\le D\\d\in\ws(y)}}2^{\omega(d)}
     \sum_{a\in\cR(d)}\left|\mu(n\equiv a\bmod d)-1/d\right|.
\end{equation}
For an abstract law of lists the test at $(d,a)$ means
that the depth of $Z_p$ is at least $v_p(d)$ and its
label reduces to $a$ modulo $p^{v_p(d)}$, for every $p\mid d$.

\begin{thm}\label{th:transfer}
With $u,y,D$ as in \eqref{eq:range}, any law $\mu$ of
lists satisfies
\[
       \tv(\mu,\nu)\ll_F s^\kappa B(u)+\cE(\mu;D).
\]
If $\mu\le L\nu$, one may replace $s^\kappa$ by
$s^{\kappa-1}\min(L,s)$.
The same improved bound holds for $\tv(\mu_Z,\nu)$ when
$\mu$ is a probability on the integers in $(N,2N]$,
$N\ge D^C$, and $\mu(n)\le L/N$, with the error
\eqref{eq:level}.
\end{thm}

The two domination hypotheses in this theorem are different.
Even a uniform integer in the interval can give much more
mass than $\nu$ to an individual list with large product.
Section~\ref{sec:transfer} gives the passage between the
two estimates.

A version of the construction uses sets. In this case exact
uniformity for each $d\le D$ would force the cardinality to
be a multiple of their least common multiple.

\begin{cor}\label{cor:sets}
For each fixed $a>0$, increasing $C$ in \eqref{eq:range}
in terms of $F,a$, there is a subset of the interval of
cardinality $\asymp_F N/\min(L,s)$ whose uniform measure gives
each residue class modulo each $d\le D$ mass
$1/d+O(D^{-a})$ and for which the absolute discrepancy
in \eqref{eq:parity} is $\gg_F s^{\kappa-1}\min(L,s) B(u)$.
\end{cor}

These statements concern the worst case over sampling laws.
They give no such lower bound for a uniform integer. Also
the sign in \eqref{eq:parity} omits all primes above $y$.
The theorem leaves open cancellation for the full Liouville
function on the values of an irreducible quadratic.

\section{Comparison with earlier work and outline}\label{sec:scope}

\subsect{Sampling laws}
The comparison of the small prime factors of a uniform
integer with independent local variables goes back to
Kubilius \cite{Kubilius} and Barban and Vinogradov \cite{BV}.
For the uniform integer, Tenenbaum \cite{Tenenbaum} gives
asymptotics in parts of the range, involving the Buchstab
and Dickman functions. See also Ford \cite[Theorem~A]{FordShift}
for the uniform case and \cite[Theorem~1]{FordShift} for
shifted primes under a distribution hypothesis.
For simultaneous counts on disjoint sets of primes
see Ford \cite[Theorem~1]{FPois}.
Chen, Jaramillo and Yang \cite{CJY} treat a general class
of integer-valued random variables. Gounder and Schmidt
\cite{Gounder} consider what happens when the observed
primes are selected from a larger set.

For polynomial values, one can also ask how many prime
factors must be removed before the two lists can be coupled.
In \cite{Delete} the integer is uniform on the interval
and the threshold comes from the size of the sample space.
Here the prescribed information is a family of congruences.
We make the interval long enough to vary the distribution
within those constraints. This change allows both a
uniform upper bound and the construction of laws attaining
its order.

\subsect{A sieve level}
The closest general estimate for comparison is Gorodetsky's
theorem on a Kubilius model for sieve-theoretic sequences
\cite[Theorem~2.3]{Gorodetsky}. It controls total variation
of the vector of valuations by a term from the local model
and a sum of divisibility errors. Its local term includes a
tail beyond a product cutoff and an average of a sieve error
depending on the remaining level. See also the applications
in \cite[\S2]{Gorodetsky}, including polynomial values.
The factor $2^{\omega(d)}$ in \eqref{eq:level} already
occurs in Arratia's absolute inclusion-exclusion estimate
\cite[(17)]{Arratia}, and in the error $D_2$ in
\cite[Theorem~2.3]{Gorodetsky}. The latter also has a
term depending on the local ratios of divisibility probabilities.
Theorem~\ref{th:transfer} concerns the local probabilities
of a fixed squarefree polynomial and keeps the individual
residue labels. We specify the size of the error at the
full level $D$, including the effect of an upper bound on
the point masses. Theorem~\ref{th:main} tests the precision
of that estimate by identifying matching examples.

The issue of sign changes invisible to a sieve is classical,
as discussed for example in \cite{FI}. On the related
question of the mass of primes under sieve hypotheses,
see Ford \cite{FordAS} and Ford and Maynard \cite{FMFifths}.
For $n^2+1$, Wang \cite[Theorem~1.7]{Wang} constructs finite
sets with matching divisibility counts up to a given level,
even with prescribed residues on the hitting patterns,
and opposite values of the full Liouville function.
We ask for uniformity in \emph{all} residue classes
and measure the maximum discrepancy from a specified
reference law. Here even the sign
restricted to primes up to $y$ can detect the full order
of the remaining uncertainty. The construction is
also sensitive to the size of the individual masses.
In a different setting, Chatterjee \cite[Theorem~1.1]{Chatterjee}
studies two shifts of a truncated M\"obius function over
$\mathbb F_q[t]$ with $q\ne2$ fixed. The object of that result
is a correlation for the given sampling law.

\subsect{Dependence on the dimension}
The first version \cite{SaddleOne} proves the two estimates
for $\kappa=1$. To see the difficulty in higher dimension,
write $t_p=s\log p/\log y$ and consider the primes with
$1\le t_p\le s$. Their total probability of divisibility,
summed over the primes, is $\kappa\log s+o(1)$.
A difference in one coordinate has norm two.
Summing the absolute values of differences at the level
boundary, even with a suitable stopping rule, leads to a
factor $s^{2\kappa-1}$ in front of $B(u)$.
The exponent $2\kappa-1$ is correct without a density
restriction for $\kappa=1$ only. The desired factor is
$s^\kappa$. For a fixed density bound it is $s^{\kappa-1}$.

\subsect{Two upper estimates}
Each observed residue comes with a path of reductions
modulo smaller powers. Section~\ref{sec:free} separates
the very small primes and the powers above the first.
For the remaining binary choices we use the same cutoff
on every list. The Fourier inversion of its error can be
performed at a parameter chosen separately on each list.
This flexibility would be of little use if we had to
know the probability of the entire list.
Sections~\ref{sec:boundary}--\ref{sec:deficit} show how to
retain only tests below the level, with the factor
$2^{\omega(d)}$ in \eqref{eq:level}. The proof uses a
second bound in which many terms above the level telescope.
For bounded density we can take expectations of Fourier
products directly in the model. Sections~\ref{sec:bounded}
and~\ref{sec:fourier} give the additional saving of $s$.
Section~\ref{sec:transfer} transfers an estimate for the norm
of the entire remainder to uniform integers.
We apply the unrestricted estimate at prime arguments
in Section~\ref{sec:primes}.

\subsect{Where a change of sign can be made}
An arbitrary change of inclusion probabilities above $D$
may give negative masses. In Sections~\ref{sec:prob}--\ref{sec:inverse}
we place extra mass where a change of sign will be made.
A derivative of order $\kappa$ produces a positive
convolution of Dickman functions. Applied to the
oscillating part of the change, the same differentiation
replaces each Buchstab function by a measure of finite
variation. These two calculations give changes of
comparable size. To work with $N$ as small as a fixed
power of $D$, we approximate Boolean functions while
preserving centred factors in every term. The resulting
frequencies avoid all prescribed denominators. A final
finite-dimensional correction enforces exact uniformity.

\section{The local model and exponential weights}\label{sec:model}

Constants in the proof may depend on $F$.
For the unrestricted bound we first require
$u\ge u_0$ and $\log y\ge A_0s^2$, with $u_0,A_0$
sufficiently large. In \eqref{eq:range} we can then take
$A\ge4A_0$, since we shall also apply this bound at $12u$
and $s(12u)\le2s(u)$ for large $u$. We choose $C$ last.
Write
\[
  H=\frac{\log y}{s},\quad t_p=\frac{\log p}{H},\quad
  T=us=\frac{\log D}{H},\qquad
  \ell(d)=\frac{\log d}{H}.
\]
Thus $H\ge A_0 s$, and $e^s\asymp us$.
For a set $S$ of primes put $\ell(S)=\sum_{p\in S}t_p$.

\subsect{The depths}
At $p$, the states at depth $j$ are the roots of $F$
modulo $p^j$. The parent at depth $j-1$ is given by reduction.
Depth zero has one state. If $K_p$ is the random depth in
the model, then, for $j\ge1$,
\begin{equation}\label{eq:g}
  g_j(p)=\Prob_\nu(K_p\ge j)=\rho(p^j)/p^j\ll p^{-j},
       \qquad w_p=g_1(p).
\end{equation}
Indeed, at the good primes each simple root lifts uniquely.
For the remaining finitely many primes, the resultant of $F$
and $F'$ bounds $v_p(F')$ at every sufficiently deep root.
For a bound $b$ on this valuation, roots at depth $j>2b$
in the same class modulo $p^{b+1}$ agree modulo $p^{j-b}$,
by subtracting their polynomial values. This proves
\eqref{eq:g}. In particular $\rho(d)\ll_\eps d^\eps$
by multiplicativity. Our notation for a path at one prime
will include every ancestor from the root to the observed state.
Dead ends in this tree are allowed.

\subsect{Sums at primes}
Use the prime ideal theorem in a fixed number field, or
effective Chebotarev \cite{LO}, in the form
\begin{equation}\label{eq:pnt}
 \sum_{p\le x}\rho(p)\log p=\kappa x+O_F(x\exp(-c_F\sqrt{\log x}))
 \qquad (x\ge2).
\end{equation}
Outside a fixed finite set of primes, the roots of the
different irreducible factors are disjoint by the
resultant criterion. Each factor contributes the number
of prime ideals of norm $p$ in the field generated by one
of its roots. This follows by factoring its minimal polynomial,
first rescaling the root to make it integral if necessary. Higher residue degrees contribute
$O_F(\sqrt x\log^2 x)$, and a possible fixed exceptional zero
is harmless in \eqref{eq:pnt}. In degree one this is just the
prime number theorem.

The principal range in the proof will be
\[
               W=\{p: 1\le t_p\le s,\ w_p>0\}.
\]
We omit $p$ with $w_p=0$ from products when convenient.
For every fixed $b>0$, increasing $A_0$ if necessary, the
following estimates hold on all subintervals $J$ of $[1,s]$,
with either choice of endpoints,
\begin{align}
 \sum_{t_p\in J} w_p
     &=\kappa\int_J\frac{\dd t}{t}+O(\exp(-c\sqrt H)),\label{eq:measure}\\
 \sum_{t_p\in J}w_p e^{b t_p}
     &=\kappa\int_J e^{b t}\frac{\dd t}t+O_b(\exp(-c\sqrt H)).
                                                   \label{eq:tilt}
\end{align}
We only need boundedly many $b$. For the second estimate sum
by parts in \eqref{eq:pnt} with weight
$x^{-1+b/H}/\log x$. The errors at the endpoints and in the
integral are exponentially small since
$b t\le(c_F/2)\sqrt{Ht}$ throughout this range.
The same proof with $b=0$ gives the first estimate.
Multiplication by a function on $[1,s]$ with supremum and total
variation at most a fixed power of $s$ costs this power in
the error. On $[s/2,s]$ the error in \eqref{eq:measure}
is $O(e^{-25s})$ if $A_0$ is large, by the same
partial summation with $\sqrt{Ht}\ge\sqrt{A_0/2}\,s$.
Thus here we can even multiply by functions with supremum
and total variation bounded by $e^{12s}$.
We also use
\begin{align}
 \sum_{t_p\le1}w_p t_p&\ll1,\qquad
 \sum_{a<t_p\le b}w_p\ll 1+\log(b/a)
                      \qquad(0<a<b\le s),             \label{eq:small}\\
 \sum_{p\in W}w_p^2 e^{2t_p}
    +\sum_{p\in W}\sum_{j\ge2}j^4g_j(p)e^{jt_p}
     &\ll \exp(-H/2).                                 \label{eq:higher}
\end{align}
The first line follows from partial summation, and in the
second line one can sum over integers at least $e^H$.

\subsect{The normalizing product}
It follows that
\begin{align}
 \sum_{p\in W}w_p&=\kappa\log s+o(1),\notag\\
 \mathcal N=\prod_{p\in W}(1+2w_p e^{t_p})
    &\asymp s^{2\kappa} e^{2\kappa I(s)}.                           \label{eq:Z}
\end{align}
In fact the logarithm of the product is
$2\kappa\int_1^s e^t\dd t/t+o(1)$.
Replacing $w_pe^{t_p}$ by $\sum_{j\ge1}g_j(p)e^{jt_p}$
in any subproduct changes it by a factor $1+o(1)$.
The exponent $s$ in $t_p$ is chosen so that the mean
of the sum of the $t_p$ under the corresponding exponential
weight is close to $T$.

\section{Concentration at the upper end of the prime range}\label{sec:local}

The elementary local estimate below will serve both for
upper bounds and for detecting a signed main term. We use the
Fourier transform
$\widehat f(\tau)=\int f(x)e^{-\ip\tau x}\dd x$ on the line.

\Needspace{11\baselineskip}
\begin{lem}\label{lem:local}
At each prime of $W$ let $J_p$ be independent variables
with probabilities proportional to
\begin{equation}\label{eq:J}
       1,\quad 2g_j(p)e^{jt_p}\quad(j\ge1)
\end{equation}
at $0,j$ respectively. One may omit all $j\ge2$.
If a sum $V$ of the $J_p t_p$ includes all primes of
$W$ with $s-1\le t_p\le s$, then
\begin{equation}\label{eq:conc}
         \sup_x\Prob(V\in[x,x+1])\ll 1/(s\sqrt u).
\end{equation}
The same holds after adding an independent variable.
For the sum over all of $W$ with the binary choice,
and every fixed smooth compactly supported $h$,
\begin{equation}\label{eq:local}
   s\sqrt u\,\E h(V-T)\ \longrightarrow\
                   \frac1{\sqrt{2\pi}}\int_\R h(v)\dd v .
\end{equation}
\end{lem}

\begin{proof}
Write $\varphi(\tau)=\E e^{\ip\tau V}$. The pair of
outcomes $0,1$ at the indicated primes gives
\[
  |\varphi(\tau)|\le
  \exp\left(-c\sum_{s-1\le t_p\le s}
               w_pe^{t_p}(1-\cos(\tau t_p))\right).
\]
Indeed expand the square of each modulus, keeping just this
pair in its deficit from one, and use \eqref{eq:higher}.
The sum of the weights here is $\asymp u$ by \eqref{eq:tilt}.
For $|\tau|\le 1/s$ the exponent gives the bound
$\exp(-c' u s^2\tau^2)$. For $1/s\le|\tau|\le s$ we get
$\exp(-c' u/s^2)$. To see this, apply \eqref{eq:tilt}
to compare the sum with the integral, where $e^t/t\asymp u$
on this last unit interval. The integral of $1-\cos(\tau t)$
over any interval of length one is at least
$1-|\sin(\tau/2)/(\tau/2)|\gg\min(1,\tau^2)$.
The error from the comparison is negligible even at the
lower endpoint. A fixed positive multiple of
$(\sin(x/2)/(x/2))^2$, translated to the centre, majorizes
the interval indicator. Its Fourier transform is supported
on $[-1,1]$. Integration proves \eqref{eq:conc}.

In the binary case over $W$, \eqref{eq:tilt} and
\eqref{eq:higher} give
\begin{align*}
 \E V&=2\kappa\int_1^s e^t\dd t+o(1)=T+O(1),\\
 \operatorname{Var} V&=2\kappa\int_1^s t e^t\dd t+o(1)
                                  \sim s^2u .
\end{align*}
Since the summands are bounded by $s$, the sum of their
centred absolute third moments is $O(s^3u)$. Taylor expansion
of the characteristic functions now gives
\[
 \E\exp\left(\ip v\frac{V-T}{s\sqrt u}\right)\to e^{-v^2/2}
 \quad\text{for each fixed }v.
\]
For $h$ of Schwartz class with compactly supported Fourier
transform, inversion and the two bounds for $\varphi$ give
\eqref{eq:local} by dominated convergence on the central arc
and the exponential estimate off it.
For general $h$ as in the statement, approximate in the
Schwartz space by multiplying $\widehat h$ by a smooth cutoff
equal to one on larger and larger intervals. By \eqref{eq:conc}
the left side of \eqref{eq:local} is bounded in absolute value
by a constant times $\sup_v(1+v^2)|h(v)|$, uniformly in $u$.
This proves the assertion.
\end{proof}

We will in particular use real $f\in C_c^\infty(0,1)$ with
\begin{equation}\label{eq:f}
       \int f=0,\qquad \int e^{-v}f(v)\dd v>0 .
\end{equation}
We take $f=\psi^{(\kappa)}$ for a nonzero nonnegative
smooth function $\psi$ compactly supported in $(0,1)$.
Integration by parts gives \eqref{eq:f}.
For $w_S=\prod_{p\in S}w_p$ one has
\begin{align}
  \sum_{S\subset W} 2^{|S|}w_S f(\ell(S)-T)
    &\asymp s^{2\kappa-1} B(u),\label{eq:signal}\\
  \sum_{S\subset W} 2^{|S|}w_S |f(\ell(S)-T)|
    &\ll s^{2\kappa-1} B(u).\label{eq:absolute}
\end{align}
Indeed the first expression is
$\mathcal N e^{-T}\E[e^{-(V-T)} f(V-T)]$. Use \eqref{eq:Z}
and \eqref{eq:local}, and use \eqref{eq:conc} for the second
expression. In either sum the part with $|S|>4u$ is
$o(s^{2\kappa-1} B(u))$ in absolute sum. Under the binary law of the
lemma the number of selected primes has mean
$2\kappa\int_1^s e^t\dd t/t+o(1)\sim u$. Its exponential
moment at $1$ is at most the exponential of $e-1$ times
this mean, so the asserted tail is exponentially small
in $u$ before undoing the tilt.

\section{Separating prime powers from binary choices}\label{sec:free}

We prove the bound in Theorem~\ref{th:transfer} without a
density restriction. For an observed path $v_0,\ldots,v_m$
at $p$ use the identity
\begin{equation}\label{eq:path}
      \delta_{v_m}=\delta_{v_0}
           +\sum_{j=1}^m(\delta_{v_j}-\delta_{v_{j-1}}).
\end{equation}
Here $\delta$ denotes point mass and $\|\cdot\|_1$ is the
sum of absolute masses. Each difference has norm two and
is known once the path reaches the labelled state $v_j$.
For a product over different primes the norm is the product
of the norms. For instance the difference on a pair of
binary coordinates, applied to a function $h$, is
$h(1,1)-h(1,0)-h(0,1)+h(0,0)$, of absolute value four
for parity. For $d\in\ws(y)$ let $I_d$ indicate that the
path at every $p\mid d$ reaches depth $v_p(d)$, without
specifying labels. Then
\[
            \E_\nu I_d=g(d)=\prod_{p^j\Vert d}g_j(p).
\]

\subsect{The binary estimate}
Restrict to $W$, truncating the paths at depth one.
Let $A\subseteq W$ be the set of positive depths. For
$S\subseteq A$ let $b_S$ be the tensor product of the
differences at the primes in $S$ and the point masses at
depth zero elsewhere. The observed point mass is
$\sum_{S\subseteq A}b_S$. In particular $\|b_S\|_1=2^{|S|}$.

\begin{prop}\label{prop:binary}
Fix $T/2\le R\le T$. There are numbers $p_S\in[0,1]$ and
$c_S\in[0,C_F]$, supported on $\ell(S)\le R$, such that
for every labelled observation
\begin{align}
 \norm{\sum_{S\subseteq A}(1-p_S)b_S}_1
   &\le\sum_{S\subseteq A}2^{|S|}c_S,            \label{eq:binary}\\
 \sum_{S\subseteq W} 2^{|S|}w_S c_S
   &\ll \frac{e^{-R}\mathcal N}{s^\kappa\sqrt u}.         \label{eq:bcost}
\end{align}
The same bounds hold when any collection of primes is
omitted, with the original $\mathcal N$ on the right.
\end{prop}

The assertion about omissions follows by setting the
omitted depths equal to zero and using $c_S\ge0$.
We prove the proposition in the next three sections.
First we deduce the unrestricted bound, keeping track of
how often each test occurs.

\subsect{A stopping rule for $t_p<1$}
For an integer budget $j$ approximate the point mass on
these primes by a sum $P_j$ of products from \eqref{eq:path}.
We need an error bound $L_j$ which is a positive sum of
the $I_d$ with $\ell(d)\le j$ and satisfies
\begin{equation}\label{eq:smallstop}
             \E_\nu L_j\ll e^{-10j}.
\end{equation}
Take $P_j=0$, $L_j=1$ for $0\le j\le a_0$, where $a_0$
is a sufficiently large fixed integer. For $j>a_0$ expand
in decreasing order of primes. Along a branch write the
selected primes, with repetition for powers, as
$p_1\ge\cdots\ge p_h$, with scores $t_i=t_{p_i}$ and
partial sums $b_i=t_1+\cdots+t_i$. Stop at the first
\begin{equation}\label{eq:stop}
                         b_i+a_0t_i>j.
\end{equation}
At this prime, if the first stopping depth is reached,
combine the differences from that depth onwards into a
single difference, leaving the smaller primes unexpanded
in this term. The lower depths still lead to branches
continuing to smaller primes. Keep only the fully expanded
terms in $P_j$. The norm of the omitted terms is bounded by
\[
             L_j=\sum_{d\text{ stopped}}2^{\omega(d)} I_d .
\]
Each stopped product occurs once, and $b_i\le j$ at
stopping by $t_i\le t_{i-1}$, or by $t_1<1$ at the first
step.

For a stop at step $h$ with $e^{-i-1}\le t_h<e^{-i}$ we have
$h\ge i/\log(1+1/a_0)$. Indeed
$a_0t_l<a_0t_h+\sum_{v=l+1}^h t_v$ for $l<h$, so
$t_{h-v}\le t_h(1+1/a_0)^v$. This gives
$j<b_h+a_0t_h\le a_0t_h(1+1/a_0)^h$, and $j>a_0$.
Fix $1<\lambda<\sqrt2$. On this group of products insert
the weight $e^{10\ell(d)}\lambda^h$ in the expectation.
The resulting sum is bounded by
\[
 \prod_{e^{-i-1}\le t_p<1}
   \left(1+2\sum_{v\ge1} g_v(p) e^{10v t_p}\lambda^v\right)
                    \le e^{C_1(i+1)}.
\]
Use \eqref{eq:small} for the first powers and
\eqref{eq:g} for the higher powers, since
$\lambda p^{-1+10/H}$ stays bounded away from one.
The constant $C_1$ is independent of $a_0$.
Removing the weight costs at most
$e^{-10j+10a_0}\lambda^{-i/\log(1+1/a_0)}$.
Choosing $a_0$ large enough and summing proves
\eqref{eq:smallstop}.

\subsect{The higher powers on $W$}
At each prime in $W$ retain the point mass at depth
$\min(1,K_p)$, plus the differences in \eqref{eq:path}
at depths at least two. In any fixed order of these
primes, accumulate only the scores of the chosen
differences. Thus a choice of depth $v\ge2$ costs $vt_p$.
Stop when the cumulative score reaches $T/5$, again
telescoping from the first stopping depth at the last
prime. The score of a stopped product lies between
$T/5$ and $T/5+2s$. The factors left binary and the
unexpanded factors have norm one. The bound by the sum of
$2^{\omega(d)} I_d$ over these stops has expectation
$O(e^{-2T})$ in the model, since
\begin{equation}\label{eq:highbudget}
     \prod_{p\in W}\left(1+2\sum_{v\ge2}
                g_v(p)e^{10v t_p}\right)\ll1
\end{equation}
by summation over integers above $e^H$.

\subsect{The combined error at each product}
For an unstopped choice of higher powers with product
$d$ of score $r<T/5$ we still have the primes with
$t_p<1$ and the binary choices on $W$ away from $d$.
Use $P_{\lfloor T/5\rfloor}$ on the former, at cost
$O(e^{-2T})$ in model expectation after summing over
$d$ by \eqref{eq:highbudget}. Write this approximation as
the sum of $P_j-P_{j-1}$, $1\le j\le\lfloor T/5\rfloor$.
The norm of a difference is at most $L_j+L_{j-1}$.
Apply Proposition~\ref{prop:binary} with $R=T-j-r$.
By independence the model expectation of the combined
error majorant is
\[
 \ll e^{-2T}+
 \frac{e^{-T}\mathcal N}{s^\kappa\sqrt u}
    \sum_{j\ge1} e^j e^{-10(j-1)}
    \prod_{p\in W}\left(1+2\sum_{v\ge2}g_v(p)e^{vt_p}\right)
       \ll s^\kappa B(u).
\]
Here the binary error majorant was multiplied by
$2^{\omega(d)} I_d(L_j+L_{j-1})$. All products in the
approximation and in the error bounds have score at most
$T$, including those from either stop.

For a fixed product of the primes with $t_p<1$,
membership in $P_j$ begins when $j>a_0$ and all the
thresholds in \eqref{eq:stop} have been passed.
It therefore occurs in at most one difference $P_j-P_{j-1}$.
It can be a stopped product for at most one $j>a_0$,
since the last threshold exceeds the preceding one by at
most the last score, less than one. For a single factor
the threshold is below $a_0+1$. The empty test in the
first $a_0+1$ bounds costs only a constant.
In the full product the small primes, higher powers on
$W$ and first powers on $W$ are uniquely identifiable.
It follows that each coefficient in the approximation
has norm $O_F(2^{\omega(d)})$ per labelled test, and
the positive majorant has the same bound per unlabelled
test. Comparing both with the model thus adds only
$O_F(\cE(\mu;D))$. This proves the unrestricted assertion
of Theorem~\ref{th:transfer} subject to the proposition.

\section{A second bound at the boundary}\label{sec:boundary}

We start the proof of Proposition~\ref{prop:binary}.
Fix a smooth function $0\le\theta\le1$ which vanishes for
$v\le-1$, equals one for $v\ge0$, and satisfies
$\|\theta^{(j)}\|_\infty\le C^{j+1}(j!)^2$.
For example integrate a normalized bump formed from
$e^{-1/x}$ on $x>0$, extended by zero to the left, and
its reflection at the other endpoint. Cauchy's estimate
on a disk of radius $x/2$ bounds the derivatives by
$j!(2/x)^j e^{-c/x}$ before multiplication. Maximizing
over $x$ gives the required bound.

Take $b=R-4$ and $p_S=1-\theta(\ell(S)-b)$. Write
\[
           D_b(A)=\sum_{S\subseteq A}b_S\theta(\ell(S)-b).
\]
Call a positive sum of tests admissible if its coefficients
and model expectation satisfy the bounds in
Proposition~\ref{prop:binary}. We seek an admissible
majorant of $\|D_b(A)\|_1$. We will give different bounds
according to $A$. Each bound will have coefficients
independent of $A$, so that adding finitely many of them
gives one majorant for all lists.

\subsect{Stopping just before a crossing}
We have the elementary bound
\begin{equation}\label{eq:front}
 \norm{D_b(A)}_1\le 3
   \sum_{\substack{S\subseteq A\\b-s\le\ell(S)\le b}}2^{|S|}.
\end{equation}
For scores in $(b-1,b]$ take absolute values directly.
For a score strictly above $b$ order the chosen primes
in increasing order. Retain the prefix $S$ just before
the first crossing of $b$. The remaining primes are a
nonempty subset of those after this prefix whose
individual score exceeds $b-\ell(S)$. Conversely every
such nonempty subset gives precisely this prefix, since
the scores increase. Summing the tensor differences over
these subsets gives the difference between the observed
point mass on the eligible coordinates and the mass at
depth zero, of norm at most two. This proves
\eqref{eq:front}. The order of expansion here is opposite
to the one used for \eqref{eq:stop}.

\subsect{Typical tests}
Use the probability $\Prob_*$ on subsets of $W$ given by
\[
          \Prob_*(S)=2^{|S|}w_S e^{\ell(S)}/\mathcal N.
\]
It is the binary law of Lemma~\ref{lem:local}.
Call $b-s\le\ell(S)\le b$ the boundary. From
\eqref{eq:front} we can afford all boundary tests
in any family of $\Prob_*$-probability $O(e^{-10s})$.
Their contribution is $\ll e^{-b+s} \mathcal N e^{-10s}$
in model expectation. We will also use the admissible sum
\begin{equation}\label{eq:cheap}
     e^{-10s}\sum_{S\subseteq A,\,\ell(S)\le b}
                      2^{|S|}e^{-(b-\ell(S))}.
\end{equation}

Partition $[1,s]$ into cells $[i,i+1)$ for integers
$1\le i<J=\lfloor s\rfloor-1$, with last cell $[J,s]$.
Put $I_0=\lceil s/4\rceil$, $l_*=\lfloor2s/3\rfloor$,
$\alpha_l=1-l/s$. For a subset $S$ put
\begin{align*}
 U_S(a)&=\sum_{p\in S}\frac{t_p}{s} e^{-at_p},\\
 J_l(S,\tau)&=\sum_{\substack{p\in S\\ t_p\ge s-s/(1+l)}}
                    e^{-\alpha_l t_p}(1+\cos(\tau t_p)).
\end{align*}
Call a boundary test good if it meets every cell from
$I_0$ to $J$ and satisfies
\begin{align}
  U_S(\alpha_{l+1})&\le K e^l/(1+l)
                 &&(0\le l\le l_*),                    \label{eq:U}\\
  J_l(S,\tau)&\ge c_0 e^l/(1+l)^3
                 &&(1\le l\le l_*,\ |\tau|\le e^{10s}),\label{eq:Jgood}
\end{align}
where $l$ runs over integers. Here $K$ will be large
and $c_0>0$ small.

\begin{lem}\label{lem:good}
The probability under $\Prob_*$ of the boundary tests
that are not good is $O(e^{-10s})$.
\end{lem}

\begin{proof}
For independent variables taking values in $[0,M]$,
whose sum has mean $m$, the probabilities that their sum is
at most $m/2$ or at least $x\ge4m$ are bounded by
$e^{-c m/M}$ and $e^{-c x/M}$, respectively. Apply the
exponential moment bound at $\pm1/M$, using a chord of
the exponential on the interval of length one.

The mean number chosen in cell $i$ is $\gg e^i/i$ by
\eqref{eq:tilt}. The expectation on the left of \eqref{eq:U}
is $\ll e^l/(1+l)$ by integrating $e^{(l+1)t/s}/s$
over $[1,s]$ using \eqref{eq:measure}. Here the comparison
error is $O(e^{l+1-c\sqrt H})=o(e^l/(1+l))$ uniformly in
$l\le l_*$. The individual
weights are $O(1/s)$ since $\alpha_{l+1}\ge1/4$. The
upper tail bound therefore suffices after choosing $K$.

On an interval of length $d$ inside $[0,s]$ the average of
$1+\cos(\tau t)$ is $\gg (d/s)^2$. For $|\tau|\le1/s$
this is immediate. Otherwise use
$1-|\sin x/x|\gg\min(1,x^2)$ with $x=\tau d/2$.
In \eqref{eq:Jgood}, the interval of length $s/(1+l)$
lies in $[s/2,s]$. Use the precision stated after
\eqref{eq:tilt} on this interval. Since
$e^{lt/s}\ge e^{l-1}$ there, the expectation on the left
is $\gg e^l/(1+l)^3$, uniformly in the indicated frequencies.
Every weight is at most $2e^{-s/6}$. The lower tail bound
at twice the proposed threshold, with $c_0$ small, thus
costs at most $\exp(-c e^{s/6})$ at any one frequency.
Use a grid of mesh at most $e^{-3s}$, with $O(e^{13s})$
points. On the boundary the Lipschitz constant is at most
$\ell(S)\le T\ll e^s$. Interpolation and summation over
the grid and the choices of $l$ prove the lemma.
\end{proof}

\subsect{Lists with very many entries}
Let $m_i$ denote the number of primes of $A$ in cell $i$
and $M=\max_i m_i$. Suppose $M>T^{100s}$. We claim that
the sum of the good terms of \eqref{eq:front} is bounded by
\begin{equation}\label{eq:huge}
       C T^{-5}\sum_{S'\subseteq A,\, R-s<\ell(S')\le R}2^{|S'|}.
\end{equation}
This is admissible, since its model expectation is
$\ll T^{-5}e^{-R+s}\mathcal N$. Suppose there is a good test.

If $m_i>T^6 m_{i-1}$ for some $i>I_0$, fix one such $i$.
For each good $S$, remove a prime, chosen by a fixed rule,
from cell $i-1$ of $S$. Add any unused prime of $A$ from
cell $i$. There are at least $m_i/2$ choices since
$|S|\le T$ and $m_{i-1}\ge1$. There are at most
$T m_{i-1}$ preimages, and the score increases by at most
three. This is the reason for the reserve in $b=R-4$.

Otherwise take $h$ with $m_h=M$. If $h<I_0$ and
$m_{I_0}<M/T^6$, remove one prime from cell $I_0$ and
add one from cell $h$. The same ratio of preimages to
choices is $O(T^{-5})$. In all other cases
$m_{I_0}\ge M/T^{6(s+1)}$ by the bounds on the successive
ratios. Now remove a prime from the last cell and add two
from cell $I_0$. The score decreases since $2(I_0+1)<J$
for large $s$. There are $\gg m_{I_0}^2$ choices and
at most $T^2 M$ preimages. Their ratio is $O(T^{-5})$.

After this change the score is at most $R$. As long as
it is at most $R-s$, add an unused prime from a cell of
maximum multiplicity in $A$. At every step share the
weight equally among the choices. Each further step has
at least $M/2$ choices and at most $T$ preimages, and
$2^{|S|}$ does not increase when going backwards.
For paths of $v$ further steps the factor is thus
$O(T^{-5})(2T/M)^v$, whether or not all paths from the
same $S$ have the same length. Summation gives
\eqref{eq:huge}.

By Lemma~\ref{lem:good} it remains to consider lists
containing a good boundary test and satisfying
\begin{equation}\label{eq:size}
            \ell(A)\le e^{C_0 s^2}
\end{equation}
for a fixed large $C_0$, since $\log T\asymp s$.

\section{Choosing the parameter after seeing the list}\label{sec:adaptive}

In \eqref{eq:front} we paid only for tests below the level
but lost the cancellation in the tensor differences.
Fourier inversion will recover much of that cancellation.
The choice of parameter must allow us to express the
cost through tests below the level even for an individual
list $A$. We may assume $\ell(A)>b-1$ since otherwise
$D_b(A)=0$.

\subsect{An auxiliary random subset}
Choose $S\subseteq A$ by independent choices with
probabilities $q_p=2e^{at_p}/(1+2e^{at_p})$. Write
$\Prob_a$ for this law and
\[
  m(a)=\sum_{p\in A}q_p t_p,\qquad
  V(a)=\sum_{p\in A}q_p(1-q_p)t_p^2 .
\]
Use $a=1$ if $m(1)+2\sqrt{V(1)}\le b$. Otherwise take
$a<1$ with $m(a)+2\sqrt{V(a)}=b$. Such a choice exists
by continuity, and we may take $a\ge-C_1s^2$ by
\eqref{eq:size} and $t_p\ge1$. With $m=m(a)$ and $V=V(a)$
the family
\[
      \mathcal G=\{S\subseteq A:\ell(S)\le b,\ %
                            |\ell(S)-m|\le2\sqrt V\}
\]
has probability at least $3/4$. The weight in the
inversion will be
\begin{equation}\label{eq:Y}
 Y=e^{-ab}\prod_{p\in A}(1+2e^{at_p})
   =\frac{\displaystyle\sum_{S\in\mathcal G}2^{|S|}
          e^{-(b-\ell(S))}e^{(1-a)(b-\ell(S))}}
           {\Prob_a(\mathcal G)} .
\end{equation}
This identity follows from the mass function of $S$.
We will also use
\begin{equation}\label{eq:alt}
 \sum_{\substack{S\subseteq A\\S\text{ good}}}2^{|S|}
  \le e^{|a|s}Y\Prob_a(S\text{ good}).
\end{equation}
In particular when good tests are very rare under $\Prob_a$
we may still use the elementary estimate \eqref{eq:front}.
The law $\Prob_a$ depends on $A$. In contrast,
Lemma~\ref{lem:good} used the same reference probability
for all $A$.

\subsect{The product on the Fourier side}
For $a>0$ invert $e^{-av}\theta(v)$, and for $a<0$
invert $e^{-av}(1-\theta(v))$ and subtract the result from
the observed point mass. The cost of this last mass
when $\ell(A)>b-1$ is admissible. Indeed some subset has
score in $(b-1-s,b]$, by stopping as soon as the score
exceeds $b-1$ and stepping back if it exceeds $b$.
The corresponding sum of indicators has model expectation
at most
\[
         e^{-b+1+s}\prod_W(1+w_p e^{t_p})
                       \ll e^{-b+1+s-cu}\mathcal N .
\]

With $t=t_p$, $x=e^{at}$ and $z=e^{(a+\ip\tau)t}$,
the two coefficients at an observed prime are $z,1-z$.
Taking norms in the inversion therefore gives the factor
\begin{equation}\label{eq:h}
 e^{-ab}\prod_{p\in A}(x+|1-z|)
   =Y\prod_{p\in A}(1-h_p),\quad
 h_p=\frac{2x(1+\cos(\tau t))}
              {(1+2x)(1+x+|1-z|)} .
\end{equation}
This identity uses only the distinctness of the two states.
Here the local quantities $x,z$ in the product are
evaluated at each $p$.

For $|a|<e^{-2C_0s^2}$ move the inversion parameter
to $e^{-2C_0s^2}$, leaving $\Prob_a$ unchanged.
The logarithm of each local norm is Lipschitz in $a$
with constant at most $2t_p$, since $x+|1-z|\ge x$.
By \eqref{eq:size} we can thus use \eqref{eq:h} with the
original $a$ for an upper bound at constant cost,
also when $a=0$. The transform of the function inverted
is bounded in absolute value by
\begin{equation}\label{eq:decay}
   \begin{cases}
     C e^{-c\sqrt{|\tau|}}& (a\ge1/3),\\
     \exp(Cs^2-c\sqrt{|\tau|}/(1+s))& (a<1/3).
   \end{cases}
\end{equation}
Indeed, by the derivative bounds for $\theta$, the
$L^1$ norm of the $j$th derivative is at most
$e^{Cs^2}(C(1+s^2))^j(j!)^2$ in the second range.
The prefactor includes the integral on the unbounded
half-line. In the first range we may omit both
dependences on $s$. Integrate by parts $j$ times and take
$j$ a small constant times $\sqrt{|\tau|}/(1+s)$ or
$\sqrt{|\tau|}$ respectively, rounded down.

\subsect{Small or negative parameters}
Suppose $a<1/3$. For $S\in\mathcal G$,
$b-\ell(S)\le4\sqrt V\le4s\sqrt u$, since $V\le sm$.
Put $B_*=c_0 e^{l_*}/(1+l_*)^3$.
If for any $|\tau|\le e^{10s}$ the mean of
$J_{l_*}(S,\tau)$ under $\Prob_a$ is below $B_*/4$,
the upper tail bound in the proof of Lemma~\ref{lem:good},
even with individual bound two, gives
$\Prob_a(S\text{ good})\le e^{-c B_*}$.
By \eqref{eq:alt} and \eqref{eq:Y} the sum of good tests
in \eqref{eq:front} is then bounded by a constant times
\eqref{eq:cheap}, since $s^3\sqrt u=o(B_*)$.
The other boundary tests have already been paid for.

Otherwise the mean is at least $B_*/4$ at every such
frequency. By \eqref{eq:h},
\[
        h_p\gg q_p e^{-t_p/3}(1+\cos(\tau t_p)).
\]
As $\alpha_{l_*}\ge1/3$, we get $\sum_A h_p\gg B_*$
on this frequency range. Thus \eqref{eq:h} integrated
against the absolute transform costs
$O(Y\exp(Cs^2-cB_*))$, including the tail above $e^{10s}$
by \eqref{eq:decay}. Again \eqref{eq:Y} gives a constant
times \eqref{eq:cheap}.

\subsect{Controlling the variance by a weighted count}
For the rest of the proof $1/3\le a\le1$.
Let $l=\lfloor s(1-a)\rfloor$ so that
$\alpha_{l+1}\le a\le\alpha_l$. Put $U=U_A(a)$.
Here $V\le s^2 U$ since $1-q_p\le e^{-at_p}$.
Suppose
\[
                         U>4K e^l/(1+l).
\]
For a good test $U_S(a)\le U/4$ by \eqref{eq:U}, whereas
the mean under $\Prob_a$ is at least $2U/3$ since
$q_p\ge2/3$. Each weight is $O(1/s)$, so
$\Prob_a(S\text{ good})\le e^{-csU}$.
For $a<1$ and $S\in\mathcal G$,
$(1-a)(b-\ell(S))\le4(l+1)\sqrt U$. The left side
vanishes for $a=1$. Taking $K$ sufficiently large gives
$s+4(l+1)\sqrt U-csU\le-10s$.
Thus \eqref{eq:alt} and \eqref{eq:Y} again allow us to use
\eqref{eq:front} with the admissible cost \eqref{eq:cheap}
for the good tests.

\section{The saving from the intermediate primes}\label{sec:deficit}

We finish Proposition~\ref{prop:binary}. We have
$1/3\le a\le1$ and $U\le 4K e^l/(1+l)$. In this case
the primes with $t_p\ge s/2$ will pay the cost of the
choice of $a$. We will be able to keep the saving from
all smaller primes in $W$.

For $S\in\mathcal G$ we have
\begin{equation}\label{eq:cost}
      (1-a+1/s)(b-\ell(S))\le C_K\sqrt{(1+l)e^l}.
\end{equation}
For $a<1$ this follows from $b-\ell(S)\le4s\sqrt U$.
For $a=1$ use $l=0$ and $b-m\le1+sU$ by $\ell(A)>b-1$.
With $t=t_p$, $x=e^{at}$, \eqref{eq:h} gives
\[
 h_p\ge\frac{x(1+\cos(\tau t))}{(1+x)(1+2x)}
       \ge\gamma(t)(1+\cos(\tau t)),\qquad
 \gamma(t)=\frac{e^t}{(1+e^t)(1+2e^t)},
\]
since $x/((1+x)(1+2x))$ decreases for $x\ge1$.
Also $h_p\gg e^{-\alpha_l t}(1+\cos(\tau t))$.
For $l\ge1$ the good test contained in $A$ therefore gives
\[
        \sum_{p\in A,\,t_p\ge s/2} h_p\gg e^l/(1+l)^3
                                   \qquad(|\tau|\le e^{10s})
\]
by \eqref{eq:Jgood}. This pays the cost in
\eqref{eq:cost} since
$C_K\sqrt{(1+l)e^l}-c e^l/(1+l)^3$ is bounded above.
For $l=0$ the cost was already bounded.

On $t_p<s/2$ keep the bound by $\gamma(t_p)$ only for
$p\in S$, separately for each summand of \eqref{eq:Y}.
Substituting in \eqref{eq:h} and integrating with
\eqref{eq:decay} gives the majorant
\begin{equation}\label{eq:final}
 C_F\sum_{S\subseteq A,\,\ell(S)\le b}
     2^{|S|} e^{-(1+1/s)(b-\ell(S))}\Phi(S),
\end{equation}
where
\[
 \Phi(S)=\int_{\R} e^{-c\sqrt{|\tau|}}
    \prod_{p\in S,\,t_p<s/2}
         \exp(-\gamma(t_p)(1+\cos(\tau t_p)))\dd\tau .
\]
Indeed this bounds the integral on $|\tau|\le e^{10s}$
after extending the sum from $\mathcal G$ to the indicated
sets. On the remaining frequencies use \eqref{eq:cheap},
since the integral of the tail in \eqref{eq:decay} is
$\ll\exp(-c'e^{5s})$ and $l\le2s/3$ in \eqref{eq:cost}.
The majorant \eqref{eq:final} applies as written for every
$l$. Its coefficients divided by $2^{|S|}$ are bounded
since $\Phi(S)\ll1$.

It remains to estimate its expectation in the model.
Under $\Prob_*$, the scores of the primes with
$s-1\le t_p\le s$ are independent of the variables in
$\Phi$. Their sum has concentration $O(1/\sqrt u)$ on
intervals of length $s$ by \eqref{eq:conc}.
After conditioning on all the other choices, sum
$e^{-(b-\ell(S))/s}$ over successive intervals of this
length back from $b$. Thus the desired bound follows from
\[
   e^{-b}\mathcal N\,\E_*\big[
      \ind_{\ell(S)\le b}e^{-(b-\ell(S))/s}\Phi(S)\big]
                 \ll e^{-b}\mathcal N\,\E_*\Phi/\sqrt u
\]
provided $\E_*\Phi\ll s^{-\kappa}$.

The logarithm of the expectation of the product in $\Phi$
is
\[
      -\sum_{p\in W,\,t_p<s/2}w_p(1+\cos(\tau t_p))+O(1).
\]
Indeed $2e^t\gamma(t)=1+O(e^{-t})$ and
$\sum_W w_p e^{-t_p}+\sum_W w_p^2 e^{2t_p}\ll1$.
For $|\tau|\le s$ the sum without the minus sign is at
least $\kappa\log s-O(1)$ by \eqref{eq:measure}. The
cosine integral with weight $\dd t/t$ is bounded below,
by separating $|\tau|t\le1$ and integrating by parts
on the remaining interval. For $|\tau|>s$ the tail of
$e^{-c\sqrt{|\tau|}}$ suffices. This proves the claimed
expectation bound. Adding the admissible majorants
completes the proof of Proposition~\ref{prop:binary}.

\section{A smooth cutoff for bounded densities}\label{sec:bounded}

We have proved the bound for arbitrary laws by testing
subsets of the observed primes. To save one further
factor $s$ for measures of bounded density, we keep the
differences in \eqref{eq:path} for all the prime powers
together as signed measures. The cost of the remainder will be
estimated in expectation under the model.

For a path at $p$ write
\[
 b_{p,0}=\delta_{v_0},\qquad
 b_{p,j}=\delta_{v_j}-\delta_{v_{j-1}}\quad(1\le j\le K_p),
       \qquad b_{p,j}=0\quad(j>K_p).
\]
Here $\delta$ denotes point mass. Write $b_d$ for the
tensor product over all $p\le y$ with indices $j=v_p(d)$.
For a realization $x$ of the whole list,
$\sum_{d\in\ws(y)} b_d(x)=\delta_x$. We use the sum
of absolute masses as the norm $\|\cdot\|_1$ of a signed
measure. For $0\le\theta\le1$ smooth, equal to zero on
$(-\infty,-1]$ and to one on $[0,\infty)$, put
\[
  R(x)=\sum_{d\in\ws(y)}\theta(\ell(d)-T)b_d(x),\quad
 P(x)=\delta_x-R(x),\quad P_h(x)=\int h\dd P(x).
\]
Each realized sum is finite. For $|h|\le1$, $P_h$ involves
only $d\le D$ and each coefficient at a given residue is
bounded by $2^{\omega(d)}$. In particular
\begin{equation}\label{eq:Ph}
        |\E_\mu P_h-\E_\nu P_h|\le\cE(\mu;D).
\end{equation}

\begin{prop}\label{prop:R}
One has $\E_\nu\norm{R}_1\ll s^{\kappa-1}B(u)$.
\end{prop}

Together with \eqref{eq:Ph} this proves the second assertion
of Theorem~\ref{th:transfer} since $|h-P_h|\le\norm{R}_1$.
To prove the proposition split the primes into
\[
 \cA=\{p:t_p<1\},\qquad
 \cB=\{p:1\le t_p\le s/2\},\qquad
 \cD=\{p:s/2<t_p\le s\}.
\]
It is understood that $p\le y$ here and below.
For the primes of $\cA\cup\cB$ alone, with all products
and tensors restricted accordingly, put
\[
  R_r=\sum_d\theta(\ell(d)-r)b_d,\qquad
  A(r)=\E_\nu\norm{R_r}_1 .
\]
We claim that
\begin{equation}\label{eq:wiener}
 \sum_{j\in\Z}\sup_{j\le r\le j+1}e^r A(r)
     \ll \prod_{p\in\cB} \mathfrak z_p,\qquad
 \mathfrak z_p=1+\sum_{k\ge1}g_k(p)(2e^{kt_p}-e^{(k-1)t_p}).
\end{equation}
The proof occupies Section~\ref{sec:fourier}.

To see the effect of this estimate, take the norms of the
differences over $\cD$ and use independence. This gives
\[
 \E_\nu\norm{R}_1
 \le \sum_{p\mid d\,\Rightarrow\,p\in\cD}
                2^{\omega(d)} g(d) A(T-\ell(d)).
\]
With $V$ the sum of the $J_p t_p$ over $\cD$ in
\eqref{eq:J}, the right side equals
\[
  e^{-T}\prod_{p\in\cD}\left(1+2\sum_{k\ge1}g_k(p)e^{k t_p}\right)
              \E[e^{T-V} A(T-V)] .
\]
Use \eqref{eq:conc} and \eqref{eq:wiener}. By
\eqref{eq:higher} and \eqref{eq:measure},
\begin{equation}\label{eq:gain}
 \prod_{p\in\cB}\frac{\mathfrak z_p}{1+2w_p e^{t_p}}
    =\exp\left(-\sum_{p\in\cB}w_p+o(1)\right)\asymp s^{-\kappa} .
\end{equation}
The factors $-e^{(k-1)t_p}$ in $\mathfrak z_p$ are responsible for
this gain. By \eqref{eq:Z} we obtain
$\E_\nu\norm{R}_1\ll e^{-T} \mathcal N/(s^{\kappa+1}\sqrt u)\ll s^{\kappa-1} B(u)$,
as claimed.

\section{Differences on the same path}\label{sec:fourier}

We prove \eqref{eq:wiener}. Set $\psi(v)=e^{-v}\theta(v)$,
a Schwartz function. Inverting it shows that $e^r R_r$
is given by the inverse transform, evaluated at $-r$, of
$\widehat\psi(\tau)$ times the tensor product of
\[
           \sum_{j=0}^{k} z^j b_{p,j},\qquad
          k=K_p,\qquad z=\exp((1+\ip\tau)t_p).
\]
For a fixed path the only possible output points are
its ancestors, including the observed point itself.
The coefficient of the point at depth $i$ is exactly
\begin{equation}\label{eq:coeff}
   \begin{cases}
     z^k & i=k,\\
     -z^{i+1}(1-z^{-1})&0\le i<k .
   \end{cases}
\end{equation}
This holds for every choice of the residue labels along
the path. For example, at $k=2$ the three coefficients
are $1-z,z-z^2,z^2$. The middle point is reached twice
with opposite signs. The fact that it is the very same
point matters even at a prime with several lifts.

In every output coefficient separately, take out the
powers of $z$ in \eqref{eq:coeff}. Their positive weights
are $e^{k t_p}$ or $e^{(i+1)t_p}$. The phases translate
the inverse transform by a number depending on the path
and the output. A translation changes the sum of suprema
on the unit intervals by a factor at most two.
For a Schwartz function $G$ on the Fourier side this sum
for its inverse transform is bounded by an absolute
constant times
\begin{equation}\label{eq:sob}
  \left(\int_{\R}(1+\tau^2)(|G(\tau)|^2+|G'(\tau)|^2)
                                  \dd\tau\right)^{1/2}.
\end{equation}
Indeed, use the $L^1$ norms of the inverse transform and
its derivative on the line. Apply Cauchy with weight
$1+x^2$, and then Plancherel. We may sum these estimates
over the output points and take expectations, moving the
suprema inside the sums and expectations for an upper bound.

\subsect{The range $1\le t_p\le s/2$}
The sum over $i$ and expectation over $k$ of the extracted
weight is
\[
  \E_\nu\left[e^{k t_p}+\sum_{j=1}^k e^{j t_p}\right]=\mathfrak z_p.
\]
Use these weights, normalized by $\mathfrak z_p$, to average over
paths and output points. After discarding an overall
sign, the product remaining on $\cB$ is
\[
   P(\tau)=\prod_{p\in\cB}
       (1-B_p e^{-(1+\ip\tau)t_p}),\qquad
   \Prob(B_p=1)=q_p
       =\frac{\sum_{k\ge1}g_k(p)e^{k t_p}}{\mathfrak z_p},
\]
where the $B_p$ are independent binary variables. The
value one records an output point strictly above the
observed depth on the path, in the direction of the root.
We use $\E_\dagger$ for this expectation.

Put $a_\tau=\min(1,|\tau|+1/s)$. We claim that
\begin{equation}\label{eq:P}
  \E_\dagger|P(\tau)|^2\ll a_\tau^{2\kappa},\qquad
  \E_\dagger|P'(\tau)|^2\ll1 \qquad(|\tau|\le s).
\end{equation}
For $V_p=1-B_p e^{-(1+\ip\tau)t_p}$ let $D_p=\E_\dagger|V_p|^2$.
Since $t_p\ge1$ we have $D_p\gg1$. By \eqref{eq:higher}
\[
 \log\prod_{\cB}D_p
    =-2\sum_{\cB} w_p\cos(\tau t_p)+O(1).
\]
Here and below a set under a product or sum stands for
its primes. In detail the error uses
\[
 \sum_{\cB}(1+t_p^2)\big(
    |q_p e^{-t_p}-w_p|+w_p^2+q_p e^{-2t_p}\big)\ll1 ,
\]
by \eqref{eq:higher} and integration of
$(1+t^2)e^{-t}\dd t/t$ against \eqref{eq:measure}.
Uniformly on $|\tau|\le s$ we have
\[
 \sum_{\cB} w_p\cos(\tau t_p)
    =\kappa\int_1^{s/2}\cos(\tau t)\frac{\dd t}{t}+O(1)
    =\kappa\log(1/a_\tau)+O(1).
\]
In the last step split at $1/|\tau|$ when it lies in
the interval and integrate by parts on the upper piece.
This proves the first inequality in \eqref{eq:P}.

Expanding the square of the derivative, separating the equal
indices, gives
\[
  \frac{\E_\dagger|P'|^2}{\prod_{\cB}D_p}
       \le \abs{\sum_{\cB}\frac{\E_\dagger(V'_p\ov V_p)}{D_p}}^2
             +\sum_{\cB}\frac{\E_\dagger|V'_p|^2}{D_p}.
\]
The last sum is $O(1)$ by the preceding error bound.
The sum inside the absolute value equals
\[
  \ip\sum_{\cB}w_p t_p e^{-\ip\tau t_p}+O(1)
      =\ip\kappa\int_1^{s/2} e^{-\ip\tau t}\dd t+O(1)
      \ll 1/a_\tau
\]
by \eqref{eq:measure}, proving the second inequality.
For $|\tau|>s$, the same identities with absolute values,
using $\sum_{\cB}w_p\ll\log(2s)$ and
$\sum_{\cB}w_pt_p\ll s$, give bounds polynomial in $s$
for both second moments.

\subsect{The range $t_p<1$}
For each path and output at the small primes let $U(\tau)$
be the product of the residual factors in \eqref{eq:coeff}
and let $W_0$ be the product of their extracted positive
weights. In this notation $W_0$ includes the weights for
the outputs $i=k$ as well. If $n\le\tau\le n+1$,
$n\in\Z$, each factor $1-z^{-1}$ and its derivative
are bounded by $c_p=\min(2,(2+|n|)t_p)$.
Thus
\begin{equation}\label{eq:smallres}
  \E_\nu\sum_{\text{outputs on }\cA} W_0
    \sup_{[n,n+1]}(|U|+|U'|)
       \ll (2+|n|)^{C_1}.
\end{equation}
Indeed, for $l$ nonconstant residual factors one can
absorb $1+l$ by replacing every $c_p$ by $2c_p$.
The resulting product bound is
\[
  \prod_{\cA}\left(
   \E_\nu e^{K_p t_p}
       +2c_p\sum_{j\ge1}g_j(p)e^{jt_p}\right).
\]
In its logarithm the terms without $c_p$ cost $O(1)$ by
\eqref{eq:small} and \eqref{eq:g}. The other terms cost
$O(1+\sum_{\cA}w_p c_p)\ll\log(2+|n|)$.
For the last estimate use $\sum_{t_p\le b}w_p t_p\ll b$
for $b>0$, from \eqref{eq:pnt}, and the second estimate of
\eqref{eq:small}.

\subsect{Combining the estimates}
Use \eqref{eq:sob} with $G=\widehat\psi UP$.
Split the integral into unit intervals and take the sum of the
square roots. On each interval first take the expectation
$\E_\dagger$ by Cauchy's inequality. By \eqref{eq:P} and the bounds
for $|\tau|>s$, the result is at most
\[
 C_b(2+|n|)^{-b}\sup_{[n,n+1]}(|U|+|U'|)
\]
for any fixed $b$, by rapid decay of $\widehat\psi$ and
its derivative. Multiply by $W_0$ and use \eqref{eq:smallres}.
Taking $b>C_1+2$ permits summation. The only normalization
still to be restored is $\prod_{\cB} \mathfrak z_p$. This proves
\eqref{eq:wiener} and Proposition~\ref{prop:R}.

\section{Domination on an interval of integers}\label{sec:transfer}

Let $\mu_0$ be the uniform probability on $(N,2N]$.
For any fixed $b\ge2$ and $N\ge D^{2b}$, the first part
of Theorem~\ref{th:transfer}, with $u$ replaced by $bu$,
gives
\begin{equation}\label{eq:uniform}
       \tv((\mu_0)_Z,\nu)\ll_b e^{-(b+o(1))T}.
\end{equation}
Here and below we take $A$ large enough for the fixed
values of $b$. Indeed $s(bu)=s(u)+O_b(1)$ and
$\log B(bu)=-(b+o(1))T$. The error at the moduli is
$\ll D^{b+o(1)}/N$ by counting residues and
\eqref{eq:g}. Recall that $\log D=HT$ with $H$ tending
to infinity.

We retain the norm of the entire measure in transferring
Proposition~\ref{prop:R}. In particular the following
bound will allow tests that depend on the observed output.
\begin{equation}\label{eq:vector}
            \E_{\mu_0}\norm{R}_1\ll s^{\kappa-1}B(u)
                              \qquad(N\ge D^{24}).
\end{equation}
The difficulty is that $\|R(x)\|_1$ can be very large
on individual lists. We show
\begin{equation}\label{eq:l2}
            \E_{\mu_0}\norm{P}_1^2\ll e^{2T}s^{C_2}.
\end{equation}
Invert the Schwartz function $\psi(v)=e^v(1-\theta(v))$.
At each prime use $z=\exp((-1+\ip\tau)t_p)$ in the
expansion over a path of depth $K_p$. The coefficients
are $z^{K_p}$ and $z^j(1-z)$ for $0\le j<K_p$. Hence
\[
  \norm{P}_1\le \frac{e^T}{2\pi}\int_\R
   |\widehat\psi(\tau)|\prod_{p\le y}(1+b_p K_p)\dd\tau,\qquad
                   b_p=\min(2,(1+|\tau|)t_p).
\]

On an integer $n$ split the observed primes with repetition
into a bounded number $J$ of groups of product at most $N$.
Indeed $y\le\sqrt N$, so successively filling groups gives
product at least $\sqrt N$ before the last group, and
$|F(n)|\ll_F N^{\deg F}$. Use empty groups to make $J$
fixed. Write $K_{p,l}$ for the multiplicity in group $l$.
Then
\[
 \prod_p(1+b_pK_p)^2
 \le\max_{l\le J}\prod_p (1+b_p K_{p,l})^{2J}
 \le \sum_{\substack{d\in\ws(y),\ d\le N\\d\mid F(n)}} a(d),
\]
where $a$ is multiplicative, with
\[
  a(p^j)=(1+b_pj)^{2J}-(1+b_p(j-1))^{2J}
                           \ll_J b_p j^{2J-1}\qquad(j\ge1).
\]
The first inequality uses $1+b_pK_p\le\prod_l(1+b_pK_{p,l})$.
For the second, each product is the sum of the nonnegative
$a(d)$ over divisors of the corresponding group product.
Thus the choice of groups may depend on $n$. Counting
residues for $d\le N$ bounds the expectation by
\[
   2\prod_{p\le y}\left(1+\sum_{j\ge1}a(p^j)g_j(p)\right)
             \ll (s(2+|\tau|))^{O_F(1)}
\]
by \eqref{eq:g} and $\sum_{p\le y}w_p b_p\ll\log(s(2+|\tau|))$,
as for \eqref{eq:smallres}. The triangle inequality in
$L^2$ and rapid decay give \eqref{eq:l2}.

Truncate $\|R\|_1$ at $e^{5T}$. The tail on the integers
costs $O(e^{-3T}s^{C_2})$ by \eqref{eq:l2}. For the bounded
part use \eqref{eq:uniform} with $b=12$, then
Proposition~\ref{prop:R} in the model. This proves
\eqref{eq:vector}. For $\mu\le L\mu_0$ it gives
$\E_\mu |h-P_h|\ll Ls^{\kappa-1}B(u)$. Use \eqref{eq:Ph}
to finish Theorem~\ref{th:transfer} and both upper
bounds of Theorem~\ref{th:main}.
\subsect{Choosing weights after observing the list}
Here is a consequence of keeping a bound on the norm of
the remainder. Write $H_{d,a}$ for the test of reaching
the root $a$ modulo $d$ as in \eqref{eq:level}.

\begin{prop}\label{prop:select}
With the parameters of Theorem~\ref{th:transfer}, let
$\mu$ be a probability on lists and let $\xi_i$ be a
family of complex measures on lists with
$|\xi_i|\le\mu$ in the sense of variation measures.
Take numbers $|b_i|\le1$ and include
$(\mu,1)$ among the pairs $(\xi_i,b_i)$. Put
\[
  \mathcal E_*=
   \sum_{\substack{d\le D\\d\in\ws(y)}}2^{\omega(d)}
    \sum_{a\in\cR(d)}
       \sup_i\abs{\xi_i(H_{d,a})-b_i\nu(H_{d,a})}.
\]
Then
\begin{equation}\label{eq:select}
    \sum_z\sup_i |\xi_i(\{z\})-b_i\nu(\{z\})|
          \ll s^\kappa B(u)+\mathcal E_* .
\end{equation}
One can replace $s^\kappa$ by $s^{\kappa-1}\min(L,s)$
if $\mu\le L\nu$ or $\mu\le L(\mu_0)_Z$ with $N\ge D^{24}$.
\end{prop}

\begin{proof}
Use first the point mass approximation of
Section~\ref{sec:free}. Its coefficient at $H_{d,a}$ has
norm $O_F(2^{\omega(d)})$, so the contribution of the
approximation to the left of \eqref{eq:select} is
$O_F(\mathcal E_*)$ by the triangle inequality.
For the remainder, write $R_z(x)$ for the mass at $z$
of the error for input $x$. For every $i$ we have
\[
    \abs{\int R_z(x)\dd(\xi_i-b_i\nu)(x)}
             \le\int |R_z(x)|\dd(\mu+\nu)(x).
\]
Summing after taking the supremum gives the integral of
the full norm. Its positive majorant has model mean
$O_F(s^\kappa B(u))$ and mean under $\mu$ at most this
bound plus $O_F(\mathcal E_*)$, since $(\mu,1)$ is included.
In the dominated cases use also the approximation from
Section~\ref{sec:bounded} with Proposition~\ref{prop:R}
and \eqref{eq:vector}. Taking the better bound proves
the result.
\end{proof}

\section{Polynomial values at prime arguments}\label{sec:primes}

We record an application of the unrestricted estimate.
Take $F$ as before with $F(0)\ne0$. Let $\pi_X$ be the
uniform probability on the primes in $(X/2,X]$, and
let $\nu^\times$ be the model with the independent
$p$-adic inputs uniform in $\Z_p^\times$. The observation
still includes the residue of the argument at every
observed prime power.

For $0<\theta<1$ and $\beta>0$ assume that for every $a>0$
there is $b>0$ such that
\begin{equation}\label{eq:primeassum}
 \sum_{\substack{d\le X^\theta/(\log X)^b\\d\in\ws(X^\beta)}}
  \max_{(r,d)=1}
   \left|\pi_X(n\equiv r\bmod d)-1/\varphi(d)\right|
                      \ll_a (\log X)^{-a}.
\end{equation}
Only moduli composed of small primes occur here.

\begin{cor}\label{cor:primes}
Assume \eqref{eq:primeassum}. Put $v=\theta\log X/\log y$.
For all sufficiently large $v$, and any fixed $a>0$,
\begin{equation}\label{eq:primebound}
  \tv((\pi_X)_Z,\nu^\times)
    \ll_{F,\theta,\beta,a} s(v)^\kappa B(v)+(\log X)^{-a}.
\end{equation}
If \eqref{eq:primeassum} also holds with the summand
replaced by the maximum over $(r,d)=1$ and intervals
$J\subseteq (X/2,X]$ of
\[
      \abs{\pi_X(n\in J,\ n\equiv r\bmod d)-\pi_X(J)/\varphi(d)}
\]
then the same right side in \eqref{eq:primebound}
bounds the stronger quantity
\begin{equation}\label{eq:intervals}
   \sum_z \sup_{J\subseteq (X/2,X]}
       \abs{\pi_X(n\in J,\ Z(n)=z)-\pi_X(J)\nu^\times(\{z\})},
\end{equation}
where $J$ runs over intervals.
In particular for both conclusions $\theta=1/2$ is available by the
Bombieri--Vinogradov theorem \cite{Bomb,Vino}.
The estimate in the preprint \cite[Theorem~1.1]{Dil} gives both
conclusions for every fixed $\theta<1/2+1/514$ with
$\theta>1/2$.
\end{cor}

For background on models for shifted primes see Elliott
\cite{Elliott}. When $F(t)=t+a_0$ with $a_0\ne0$,
compare Ford \cite[Theorem~1]{FordShift} and
Gorodetsky \cite[Corollary~2.2]{Gorodetsky}.
For a shift only the appropriate single residue class is
needed at each modulus. In \eqref{eq:primebound} we give the
dependence on the effective sieve level through \eqref{eq:B}.
The proof takes the prime distribution estimate as input.
In \eqref{eq:intervals} each observation may have its own
interval. The normalization is by the total number of primes
in $(X/2,X]$ throughout. This gives an aggregate absolute
error even for rare observations.

\begin{proof}
The argument through Section~\ref{sec:deficit} applies to
$\nu^\times$ with
\[
  g_j(p)=\frac{\#\{r\in\cR(p^j):p\nmid r\}}{\varphi(p^j)} .
\]
This is $O_F(p^{-j})$. Except at the finitely many prime
divisors of $F(0)$ the change in $w_p$ is $O_F(p^{-2})$.
Thus \eqref{eq:measure}--\eqref{eq:higher} still hold.
In \eqref{eq:level} use the new reference probabilities,
equal to $1/\varphi(d)$ on the unit roots and zero otherwise.

First take $v\le M\log\log X/\log\log\log X$ with $M$ a
sufficiently large fixed constant depending on $a$.
For $v$ large enough we have $y\le X^\beta$. Use level
$D=X^\theta/(\log X)^b$, with $b$ chosen for a sufficiently
large exponent in \eqref{eq:primeassum}. All test moduli
are below $X/2$ for large $X$, so nonunit roots cost
nothing. Write $E_d$ for the maximum in
\eqref{eq:primeassum}. By elementary counting and the
prime number theorem, $E_d\ll(\log X)/d$ in this range.
With $K$ fixed sufficiently large in terms of $F$,
$2^{\omega(d)}\rho(d)\le K^{\omega(d)}$. Thus
\[
 \sum_d 2^{\omega(d)}\rho(d) E_d
 \le \left(\sum_d E_d\right)^{1/2}
      \left(\sum_d K^{2\omega(d)} E_d\right)^{1/2}
 \ll (\log X)^{-a}
\]
over these moduli, since
$\sum_{d\le X}K^{2\omega(d)}/d\ll(\log X)^{O_K(1)}$
by an Euler product.
Now $u=\log D/\log y=v-O_b(\log\log X/\log y)$.
The precision condition on $\log y$ holds, and
$s(u)^\kappa B(u)\asymp s(v)^\kappa B(v)$ since
$(\log B)'(t)=-s(t)-1/(2t)$ by \eqref{eq:B}.
This proves \eqref{eq:primebound} in the first range.
For \eqref{eq:intervals} use Proposition~\ref{prop:select}
with $\xi_J$ the law of the observations restricted to
$n\in J$ without renormalizing, and $b_J=\pi_X(J)$.
The unrestricted part of that proposition applies to
$\nu^\times$ by the same changes to the local probabilities.
In the preceding calculation $E_d$ now includes the
additional maximum. The bound by elementary counting
still holds.
For larger $v$ apply the result at the cutoff giving
$v=M\log\log X/\log\log\log X$. Projection to fewer primes
cannot increase either left side by the triangle inequality, and \eqref{eq:as} bounds
the resulting error by $O((\log X)^{-a})$.

The maximal Bombieri--Vinogradov theorem for endpoint
counts gives the claim at $\theta=1/2$ by taking a
difference and normalizing. On $(X/2,X]$, primes
are automatically units for every modulus considered.
For the last assertion of the corollary write
$\theta=1/2+\delta$ with $0<\delta<1/514$.
In the row indexed by six of \cite[Theorem~1.1]{Dil}
use the divisor exponents
$v_0=9/257$ and $w_0=29/400$ and the index $j=1$.
Indeed
\[
 \begin{split}
   18\delta<v_0,\quad 13v_0+23\delta<1/2,\qquad
   1/10+17\delta/5<v_0+w_0<0.14,\\
   v_0+6\delta<w_0<1/10-3\delta-3v_0/5 .
 \end{split}
\]
All inequalities have fixed slack. Choose $\beta$ small
enough to retain them on increasing each exponent by up to
$\beta$. For every $d\in\ws(X^\beta)$ above $X^{1/4}$,
successively multiplying its prime factors, with repetitions,
first reaches $X^{v_0}$ and then, starting again with the
remaining factors, $X^{w_0}$, with these tolerances.
This supplies the two divisors whose product divides $d$.
Use the cited theorem with its endpoint maximum
and the classical maximal theorem below $X^{1/4}$, normalizing by
the number of primes in the interval.
\end{proof}

\section{Modifying the inclusion probabilities}\label{sec:prob}

We first construct two laws on prime indicators.
The problem of realizing the change of law on
$(N,2N]$ will be taken up in Sections~\ref{sec:smoothing}--\ref{sec:correction}.

For $p\in W$ let $I_p=\ind_{K_p\ge1}$. Write $U$ for the
set of $p\in W$ with $I_p=1$ and $P$ for its law in
the model. For any signed law $Q$ on subsets of $W$
write $Q(R)$ for its mass at $R$, and
\[
 m_S(Q)=\sum_{R\supset S}Q(R),\qquad
 Q(R)=\sum_{V\subset W\setminus R}(-1)^{|V|}m_{R\cup V}(Q).
\]
Here and throughout the subset inclusions allow equality.
The inversion follows by summing the alternating signs
on each intervening Boolean cube.
We have $m_S(P)=w_S$. Matching these numbers through
$\ell(S)\le T$ matches every pattern of indicators on
such an $S$, again by inclusion and exclusion.

\subsect{Two primes}
Suppose $q_1,q_2\le D$ but $q_1q_2>D$. For the two binary
indicators alone one may increase the joint inclusion
probability by $a$, keeping the marginals fixed.
In order $00,10,01,11$ the mass changes are
$(a,-a,-a,a)$, and the change in mean parity is $4a$.
With many primes, superimposing the changes creates a
problem of positivity. Many subsets can draw on the
same small mass. We arrange extra mass precisely where
the corrections are needed.

\subsect{Two changes above the level}
Take a smooth real $\chi_0$ supported in $(-1,1)$, equal
to one near zero, and set
\begin{equation}\label{eq:kink}
 h_0(x)=-\frac{x^{\kappa-1}}{(\kappa-1)!}\chi_0(x)\ind_{x<0},
       \qquad h(r)=h_0(r/s)+h_0((r+2)/s).
\end{equation}
In particular $h_0(0)=0$ also for $\kappa=1$.
Define signed measures $P^0,P^*$ by
\begin{equation}\label{eq:moments}
 \begin{split}
 m_S(P^0)&=w_S h(T-\ell(S)),\\
 m_S(P^*)&=(-1)^{|S|}w_S f(\ell(S)-T),
 \end{split}
\end{equation}
with $f=\psi^{(\kappa)}$ chosen in \eqref{eq:f}.
Both tables vanish for $\ell(S)\le T$, so both measures
have mass zero. By \eqref{eq:signal} and
$(-1)^{|U|}=\prod_{p\in W}(1-2I_p)$,
\begin{equation}\label{eq:star}
    \sum_R(-1)^{|R|}P^*(R)
       =\sum_S 2^{|S|} w_S f(\ell(S)-T)
       \asymp s^{2\kappa-1}B(u).
\end{equation}
Only part of this change can be made while retaining
positivity. We will use $P^0$ to make room for it.

\begin{prop}\label{prop:positive}
For suitable fixed $c_{+},c_*>0$ the two measures
\begin{equation}\label{eq:mix}
       Q_\pm=P+c_{+} P^0\ \pm c_* s^{1-\kappa}P^*
\end{equation}
are probability measures satisfying
$c_1P\le Q_\pm\le c_2 s P$ with $c_1,c_2>0$ fixed.
\end{prop}

To see the scale of the available mass, for every
$R\subseteq W$,
\begin{equation}\label{eq:base}
  P(R)/w_R=\prod_{p\in W\setminus R}(1-w_p)\gg s^{-\kappa}
\end{equation}
by \eqref{eq:measure} and \eqref{eq:higher}. When
$\ell(R)\le T+s+2$ one also has the reverse bound since
$\sum_{p\in R}w_p\ll(T+s+2)e^{-H}=o(1)$.
We need to control the negative part of the change to
precision $O(s^{-\kappa})$ in this ratio.
The calculation will explain both the power
$s^{1-\kappa}$ and the second term of \eqref{eq:kink}.

\section{Two convolution measures}\label{sec:renewal}

For a signed measure supported in $[1,\infty)$ and finite
on compact intervals write
\[
  E(\sigma)=\delta_0+\sum_{j\ge1}\sigma^{*j}/j!,
        \qquad \sigma_s(\dd t)=\ind_{[1,s]}(t)\dd t/t.
\]
We allow $s=\infty$ since the sums are locally finite.
Denote by $D_\infty$ the cumulative function of
$E(-\sigma_\infty)$ and by $W_\infty$ the density in
$E(\sigma_\infty)=\delta_0+W_\infty(t)\dd t$.
They vanish at negative arguments. These are the Dickman
and Buchstab functions, respectively, in their usual
normalizations. For estimates on the convergence of
$W_\infty$ to its limit see Hildebrand \cite{Hild} and
Weingartner \cite{Weingartner}. We give the derivative
bound needed for convolution powers.

\begin{lem}\label{lem:renewal}
On $[0,\infty)$, $D_\infty$ is positive, nonincreasing,
bounded and integrable. The function $W_\infty$ takes
values in $[0,1]$. With $\partial$ denoting distributional
differentiation,
\begin{equation}\label{eq:deriv}
 \partial D_\infty=\delta_0+D'_\infty(t)\dd t,\qquad
 \partial W_\infty=\delta_1+W'_\infty(t)\dd t .
\end{equation}
Both densities are bounded and integrable, and
$|W'_\infty|\ll D_\infty$ almost everywhere.
\end{lem}

\begin{proof}
For $r>0$ we have
\begin{align}
  rD_\infty(r)&=\int_{r-1}^r D_\infty(t)\dd t,       \label{eq:D}\\
  rW_\infty(r)&=\ind_{[1,\infty)}(r)
                  +\int_0^{r-1} W_\infty(t)\dd t.  \label{eq:W}
\end{align}
For the second identity distribute the factor $r$ among
the summands of the convolution. For the first the
Laplace transform of $D_\infty$ is
$z^{-1}\exp(-\int_1^\infty e^{-zt}\dd t/t)$, $z>0$.
Its negative derivative is the same transform times
$(1-e^{-z})/z$, giving \eqref{eq:D}.

We have $D_\infty=1$ on $[0,1]$ and
$rD_\infty'(r)=-D_\infty(r-1)$ for $r>1$.
A first zero is impossible by \eqref{eq:D}, giving
positivity and monotonicity. Also $D_\infty(j)\le1/j!$
at integers $j\ge1$ by induction, so it is integrable.
Equation \eqref{eq:W} gives $0\le W_\infty\le1$ by
induction on successive unit intervals, and
$W_\infty(t)=1/t$ on $[1,2]$.
Both functions are locally absolutely continuous away
from the indicated jumps. For $t>2$,
\[
   t W_\infty'(t)=W_\infty(t-1)-W_\infty(t)
                   =-\int_{t-1}^t W_\infty'(x)\dd x .
\]
Take $C$ strictly larger than the supremum of
$|W_\infty'|/D_\infty$ on $(1,2)$ and the right limit
at two. For $t>2$ this ratio is bounded by the weighted
average of its preceding values on $[t-1,t]$, with
positive weight $D_\infty$, by \eqref{eq:D}.
A first attainment of $C$ is impossible. This proves
all the assertions.
\end{proof}

Set $\Delta_j=D_\infty^{*j}$ for $j\ge1$ and
$\Delta=\Delta_\kappa$. Each function $\Delta_j$ is
bounded, integrable and positive on $(0,\infty)$.
For $z\ge x>0$,
\begin{equation}\label{eq:simplex}
                 \Delta_j(z)\le(z/x)^{j-1}\Delta_j(x).
\end{equation}
Scale each coordinate in the convolution for
$\Delta_j(x)$ by $z/x$. The volume element gives
$(z/x)^{j-1}$, and none of the factors increases.

\section{Positivity after inversion}\label{sec:inverse}

Fix $R\subseteq W$ and $r=T-\ell(R)$. Write
$\check f(v)=f(-v)$. Uniformly in $R$,
\begin{align}
  P^0(R)/w_R
       &=(E(-\kappa\sigma_s)*h)(r)+o(s^{-\kappa}),
                                                 \label{eq:Dinv}\\
  (-1)^{|R|}P^*(R)/w_R
       &=(E(\kappa\sigma_s)*\check f)(r)+o(s^{-\kappa}).
                                                 \label{eq:Winv}
\end{align}
All four main quantities are zero for $r<-s-2$.

\subsect{From distinct primes to convolutions}
By inversion the sums on the left are, respectively,
\[
   \sum_{V\subseteq W\setminus R}
     (-1)^{|V|} w_V h(r-\ell(V)),\qquad
   \sum_{V\subseteq W\setminus R} w_V f(\ell(V)-r).
\]
Write $\sigma_R'=\sum_{p\in W\setminus R}w_p\delta_{t_p}$.
Replacing subsets of cardinality $j$ by ordered lists
with repetitions, divided by $j!$, gives
$E(\pm\sigma_R')$ integrated against the respective
functions. The cost of the repetitions is
$\ll\exp(\sum_W w_p)\sum_W w_p^2$ by choosing an equal
pair of positions.

When $r\ge-s-2$, $|R|\le T+s+2$, so the discrepancy
between $\sigma_R'$ and $\kappa\sigma_s$ on any interval
is at most
\[
      E_0\ll\exp(-c\sqrt H)+(T+s+2)e^{-H}
\]
by \eqref{eq:measure}. The same bound up to a constant
holds against translates and reflections of $h,\check f$,
which have uniformly bounded variation.
Replacing the $j$ factors of a convolution one at a time
thus costs $O(j E_0(\kappa\log s+O(1))^{j-1})$.
Summing with $1/j!$ gives $O(s^\kappa E_0)$.
Together with \eqref{eq:higher} these estimates give
\eqref{eq:Dinv} and \eqref{eq:Winv}.

\subsect{The additional mass}
We claim that
\begin{equation}\label{eq:reserve}
   (E(-\kappa\sigma_s)*h)(r)
       =s^{1-\kappa}(\Delta(r)+\Delta(r+2))+O(s^{-\kappa}).
\end{equation}
All convolutions below have support bounded on the left
and can be computed locally. Write
$W_{[s]}(t)=s^{-1}W_\infty(t/s)$. Separating the tail
$t>s$ of $\sigma_\infty$ gives
\[
 E(-\kappa\sigma_s)*h
    =\Delta*(\delta_0+W_{[s]}(t)\dd t)^{*\kappa}*\partial^\kappa h .
\]
Indeed $E(-\sigma_\infty)=\partial D_\infty$, and
$E(\sigma_\infty-\sigma_s)$ is the dilation by $s$ of
$E(\sigma_\infty)$. From \eqref{eq:kink},
\[
   \partial^\kappa h
       =s^{1-\kappa}(\delta_0+\delta_{-2})+O(s^{-\kappa})\dd t,\qquad
   \norm{h^{(j)}}_\infty\ll s^{-j}\quad(0\le j<\kappa).
\]
The two atoms are positive because $h_0^{(\kappa-1)}$
jumps from $-1$ to zero. The term using only $\delta_0$
in the convolution power therefore gives the right side
of \eqref{eq:reserve}. For a term with $i\ge1$ copies of
$W_{[s]}$, put one derivative on each such factor.
By \eqref{eq:deriv} each resulting measure has variation
$O(1/s)$. The remaining derivative of $h$ has order
$\kappa-i$ and supremum $O(s^{i-\kappa})$.
Since $\Delta$ is integrable the result is $O(s^{-\kappa})$.
This proves \eqref{eq:reserve}, taking right-continuous
representatives at the jumps when $\kappa=1$.

\subsect{The oscillating part}
Write $G=E(\kappa\sigma_\infty)*\check f$.
Then $G(r)=0$ for $r<-1$, and
\begin{equation}\label{eq:domG}
        |G(r)|\ll\Delta(r)+\Delta(r+2)\qquad(r\ge-1).
\end{equation}
Indeed, distribute the $\kappa$ derivatives of the reflected
bump in $\check f$ among the $\kappa$ convolution factors,
one to each. Up to the overall sign $(-1)^\kappa$ we now
convolve the reflected bump with $\kappa$ copies of
\[
                   \delta'_0+\delta_1+W'_\infty(t)\dd t .
\]
Terms with no density factors have compact support and
are smooth. A term with $m\ge1$ density factors and $d$
copies of $\delta_1$, $d\le\kappa-m$, is bounded in
absolute value by a constant times
\[
                     \int_0^1\Delta_m(r+v-d)\dd v ,
\]
using Lemma~\ref{lem:renewal} and putting the derivatives
of $\delta_0$ on the bump. For $r>4\kappa+2$ restrict
$\kappa-m$ coordinates of $\Delta(r)$ to $[1,2]$.
Their sum $z$ satisfies $d\le z\le2\kappa$.
By \eqref{eq:simplex},
$\Delta_m(r+v-d)\ll\Delta_m(r-z)$.
Integrating the reserved coordinates with their positive
weights proves the bound by $\Delta(r)$, including the
case $m=\kappa$. On $[-1,4\kappa+2]$ one uses the positive
minimum of $\Delta(r+2)$. This proves \eqref{eq:domG}
and shows that $G$ is integrable.

Removing the tail this time gives
\[
 E(\kappa\sigma_s)*\check f
    =G*(\delta_0+s^{-1}D'_\infty(t/s)\dd t)^{*\kappa}
    =G+O(1/s),
\]
since $D'_\infty$ is bounded and integrable. Thus
\begin{equation}\label{eq:control}
   s^{1-\kappa}|P^*(R)|/w_R\ll
   s^{1-\kappa}(\Delta(r)+\Delta(r+2))+s^{-\kappa}.
\end{equation}

\begin{proof}[Proof of Proposition~\ref{prop:positive}]
Use \eqref{eq:Dinv} and \eqref{eq:reserve}. Choose $c_{+}$
small enough that the errors in $c_{+}P^0$ cost at most
$P/4$ pointwise, using \eqref{eq:base}. Then
\eqref{eq:control} permits a sufficiently small fixed
$c_*>0$ in \eqref{eq:mix} while retaining $P/2$.
The upper bound follows from boundedness of $\Delta$
and \eqref{eq:base}. Both total masses are one by
the empty test in \eqref{eq:moments}.
\end{proof}

To see the effect on the sign, retain the conditional
local laws given the indicators. For $p\in W$ the
conditional mean of $(-1)^{K_p}$ is $1$ at $I_p=0$
and $-1+O(1/p)$ at $I_p=1$ by simple lifting.
In the analogue of \eqref{eq:star} the factor $2^{|S|}$
becomes $\prod_{p\in S}(1-\E_\nu[(-1)^{K_p}\mid I_p=1])$
by linearity in each indicator.
The relative change is $O((T+1)e^{-H})$ on the support.
Use \eqref{eq:absolute} to bound the error.
For the sign of the number of primes present, the factor
stays exactly $2^{|S|}$. In either case \eqref{eq:mix}
gives a difference of order $s^\kappa B(u)$ in the mean
sign over $W$. Outside $W$ take the model and choose the
sign in \eqref{eq:mix} according to the parity there, or
its negative. This preserves all required tests by the
agreement on every pattern below the level.
We next realize this much freedom on a finite interval.

\section{Restricting the number of primes in each range}\label{sec:smoothing}

The law on $W$ can be expressed using indicators of
individual divisibilities. For a moment change $c_S w_S$,
the corresponding change of density relative to $P$ is
\begin{equation}\label{eq:anchor}
 c_S\prod_{p\in S}\frac{I_p-w_p}{1-w_p}
       \prod_{p\in W\setminus S}\frac{\ind_{I_p=0}}{1-w_p}.
\end{equation}
This follows directly by inversion or by testing the
expression against $\prod_{p\in R} I_p$ for every $R$.
For our changes $\ell(S)>T$. With $I_p=\ind_{p\mid F(n)}$
the centred factors in the first product have mean zero
modulo $p$. Hence every rational frequency occurring in
this expression has reduced denominator divisible by
$\prod_{p\in S}p>D$. This will preserve the congruence
information. The second product can have an extremely
large period. We will replace the condition of an empty
complement by a polynomial of controlled degree. First
we need to control the cost of the first product.

\subsect{Cutoff on the moment indices}
Put $a_j=s2^{-j}$ for $j\ge0$. Use the nonempty ranges
$W_j=\{p\in W:a_j/2<t_p\le a_j\}$. Take $\chi(S)$ to be
the product over $j$ of a fixed Lipschitz cutoff, in
$[0,1]$, applied to $|S\cap W_j|/u$, equal to one up to
four and zero from eight on. Put
\begin{align}
  c_S^0
    &=c_{+}\chi(S)h(T-\ell(S)),\notag\\
  c_S^1
    &=c_*s^{1-\kappa}\chi(S)(-1)^{|S|} f(\ell(S)-T). \label{eq:changes}
\end{align}
Let $H_i$ be the sum of \eqref{eq:anchor} with
$c_S=c_S^i$ for $i=0,1$. We have
\begin{equation}\label{eq:caps}
      c_3\le 1+H_0\pm H_1\le c_4 s
          \quad\text{pointwise on the binary cube}
\end{equation}
for fixed $c_3,c_4>0$.
Indeed, for the mass at $R$, replacing
$\chi(R\cup V)$ by $\chi(R)$ in the inversion costs,
after division by $w_R$,
\[
 \ll \frac1u\sum_{V\subset W}|V|w_V\ll s^\kappa\log(2s)/u .
\]
This is $o(s^{-\kappa})$, while $P(R)/w_R\gg s^{-\kappa}$ for every $R$.
With $\chi(R)$ the result at $R$ is a convex combination
of the original mass and \eqref{eq:mix} at that point.
This proves \eqref{eq:caps}. The pointwise convex
combination is used only for the inequalities. The actual
normalization comes from the inclusion probability at the
empty set.

For $\lambda_W=(-1)^{\sum_{p\in W}K_p}$ the same comparison
as after Proposition~\ref{prop:positive} gives
\begin{equation}\label{eq:signalW}
    \E_\nu H_1\lambda_W\gg s^\kappa B(u).
\end{equation}
The loss from $\chi$ is $o(s^\kappa B(u))$ by the tail estimate
following \eqref{eq:absolute}, with the multiplier
$s^{1-\kappa}$. The same bounds hold for
$\lambda_W=(-1)^{\sum_{p\in W}I_p}$. Every remaining $S$ has at
most $m=\lceil 8u\rceil$ elements per range, and hence
$\ell(S)\le \sum_{j\ge0} m a_j\ll T$.

\section{Detecting an empty complement}\label{sec:polynomials}

The small-error approximation of symmetric Boolean
functions by polynomials is well studied. See Sherstov
\cite{Sherstov} and de Wolf \cite{Wolf}. We give the
Chebyshev construction for the complement of OR in a
form with prescribed zeros. They allow us to sum the
errors over the choices made within one interval of primes.

\begin{lem}\label{lem:OR}
For integers $1\le m\le K$ there is a real polynomial $Q$
of degree $O(\sqrt{K m\log(e K/m)})$ such that
\begin{align}
 Q(0)&=1,\quad Q(1)=\cdots=Q(m)=0,\notag\\
 |Q(k)|&\le \exp(-10m\log(eK/m))\quad (1\le k\le K,\ k\in\Z).
                                                        \label{eq:Q}
\end{align}
For $0\le k\le K$ integral this gives
\begin{equation}\label{eq:comb}
 \sum_{\substack{0\le r\le m\\ r<k}}
          \binom{k}{r}|Q(k-r)|\le e^{-8m}.
\end{equation}
\end{lem}

\begin{proof}
Put $b=\lceil 10m\log(eK/m)\rceil$.
If $b\ge K/2$, use the polynomial with roots
$1,\ldots,K$ normalized at zero. Otherwise start with
$\prod_{i=1}^{b}(1-x/i)$. On integers $k>b$ its modulus
is $\binom{k-1}{b}\le(ek/b)^b$.
For every $h\ge0$ with $l=2^h b<K$, multiply by
\[
  \frac{T_d((K+l-2x)/(K-l))}
       {T_d((K+l)/(K-l))},\qquad
          d=\left\lceil 4b\sqrt{K/l}\right\rceil,
\]
where $T_d$ is the Chebyshev polynomial.
The factor has modulus at most one on $[0,K]$ and at
most $e^{-4b}$ on $[l,K]$, since
$\operatorname{arcosh}((K+l)/(K-l))\ge2\sqrt{l/K}$.
At an integer $k>b$ at least $\max(1,\log_2(k/b))$
factors give the latter gain, even if $k=K$ is a dyadic
multiple of $b$. This proves \eqref{eq:Q}, and the degrees
sum to $O(\sqrt{K b})$. For \eqref{eq:comb} use
$\sum_{r=0}^m\binom{K}{r}\le(eK/m)^m$ by inserting
the weight $(m/K)^r$.
\end{proof}

\subsect{The range of counts}
From now on put
\[
                         C_*=\log N/\log D\ge C .
\]
This need not be bounded. In any range of primes with
$a/2<t_p\le a$ the number of active primes for an integer
in our interval is at most
\begin{equation}\label{eq:K}
             K(a)=\lceil c_F' C_* T/a\rceil,
\end{equation}
where $c_F'$ is a sufficiently large fixed constant,
by the size of $|F(n)|$. Enlarge it to ensure also that
any binary vector supported on primes with product at
most $N$ respects these bounds.

For $W_j$ take Lemma~\ref{lem:OR} with $K_j=K(a_j)$ and
$m=\lceil 8u\rceil$, so that $K_j\ge m$.
Let $\widetilde H_i$ be the polynomial obtained from $H_i$
by leaving the centred factors and all denominators in
\eqref{eq:anchor} intact and replacing
$\prod_{p\in W\setminus S}\ind_{I_p=0}$ by
\begin{equation}\label{eq:polycomp}
              \prod_j Q_j\left(\sum_{p\in W_j\setminus S}I_p\right).
\end{equation}
Let $\cL$ be the set of binary vectors on $W$ with
at most $K_j$ active entries in each range.
We need both a uniform and a mean estimate for this replacement,
\begin{align}
  \sup_{\cL}|\widetilde H_i-H_i|&=o(1)\qquad(i=0,1),\label{eq:sup}\\
 \E_\nu\abs{\widetilde H_1\ind_{\cL}-H_1}
                         &=o(s^\kappa B(u)).                \label{eq:mean}
\end{align}
The second estimate is needed because the signal
\eqref{eq:signalW} is much smaller than the error tolerance
for positivity.

\begin{proof}[Proof of \eqref{eq:sup}]
Fix the active set $U$ on $\cL$.
Classify each term by $R=S\cap U$. The absolute values
of the centred factors on $R$ equal one. On $S\setminus R$
they equal $w_p/(1-w_p)$ and sum multiplicatively over
all possible subsets at cost $\ll s^\kappa$ by \eqref{eq:measure}.
The product of the remaining denominators, inverted,
is also $\ll s^\kappa$. All $c_S^i$ are bounded.
For fixed $R$, the value in \eqref{eq:polycomp} depends
only on $U\setminus R$. There is no error for $R=U$.
With $k_j=|U\cap W_j|$ and $r_j=|R\cap W_j|$, the number
of choices in this range is $\binom{k_j}{r_j}$ and
$r_j\le m$. Sum the errors, using \eqref{eq:comb} in
each range with $r_j<k_j$ and the single choice otherwise.
An upper bound is
\[
          \ll s^{2\kappa}\left((1+e^{-8m})^{O(\log(2s))}-1\right)=o(1).
\]
\end{proof}

\begin{proof}[Proof of \eqref{eq:mean}]
Consider one term with $c_S^1\ne0$. At an index in $S$
the mean absolute centred factor is $2w_p$. On $\cL$ the
difference in the complementary indicator is zero unless
some exterior prime is active, in which case it is bounded
by $e^{-8m}$. Including the denominators outside $S$ gives
an expectation bound
$\ll s^\kappa e^{-8m}|c_S^1|2^{|S|}w_S$.
Off $\cL$ the original term is zero since it requires the
active set to be contained in $S$. Use \eqref{eq:absolute}
to sum. The truncation by $\ind_{\cL}$ here concerns only
the comparison in the reference model.
\end{proof}

\section{The sign below the selected primes}\label{sec:sign}

For $t_p<1$ we need a bounded function with positive
correlation with
$\lambda_{<}=(-1)^{\sum_{t_p<1}K_p}$. A constant positive
correlation suffices since this part of the list is independent
of the variables in \eqref{eq:signalW} in the model.

For primes above a sufficiently large fixed $p_0$, take
$J_p=\ind_{K_p\ge1}$ in this section. For the other primes
take $J_p$ to be $\min(K_p,b_0)$ modulo two, with $b_0$ a
sufficiently large fixed integer. By \eqref{eq:g} we can
arrange that the probability under $\nu$ of any difference
from $K_p\bmod 2$ is at most $1/20$, by summing
$O_F(p^{-2})$ above $p_0$ and then taking $b_0$ large.
For the version counting distinct primes, use
$J_p=\ind_{K_p\ge1}$ at every prime, setting $J_p=0$ at
any fixed primes to be omitted. For sufficiently large $u$
all omitted primes lie below $W$. In this case take
$\lambda_{<}=(-1)^{\sum_{t_p<1}J_p}$ and use the indicator
sign on $W$ as well. In what follows $\lambda_y$ will denote
the corresponding full test on the observed primes.
Each bit on the integers is a function modulo $p$ or
$p^{b_0}$, and a one always requires $p\mid F(n)$.

For $a=2^{-j}$, $j\ge0$, use the range $a/2\le t_p<a$.
Its count $k$ of ones has mean $O(1)$ by \eqref{eq:small}.
The bound $K=K(a)$ of \eqref{eq:K} still holds for the
integers with a suitable $c_F'$. Put
$m_j=\lceil A_1(j+1)\rceil$, with $A_1$ a large fixed
constant. The probability in the model that any count
exceeds $m_j$ is at most $1/20$, by the exponential moment
at one and summation over $j$. For $u$ large, $K\ge m_j$
in every range.

Take the polynomial of Lemma~\ref{lem:OR} for $m_j,K$.
The polynomial
\[
          \sum_{r=0}^{m_j}(-1)^r\binom{k}{r} Q(k-r)
\]
is $(-1)^k$ for integers $0\le k\le m_j$.
For integers $m_j<k\le K$ it is bounded by one by
\eqref{eq:comb}. Let $G$ be the product over the nonempty
ranges. Then $|G|\le1$ for every vector satisfying
these count bounds $K$, in particular on our interval.
For comparison in the model only, put $G'=G$ on those
vectors and zero elsewhere. We have
\begin{equation}\label{eq:G}
           |G'|\le1,\qquad \E_\nu G'\lambda_{<}\ge4/5.
\end{equation}

\subsect{Keeping the signal}
On the integers use the two functions
\[
              V_\pm=\widetilde H_0\pm G\widetilde H_1.
\]
By \eqref{eq:caps} and \eqref{eq:sup} we have
\begin{equation}\label{eq:positive}
            c_5\le 1+V_\pm\le c_6 s
\end{equation}
for fixed $c_5,c_6>0$. These inequalities hold on the entire
part of the binary cube satisfying the bounds $K$, since
$-1\le G\le1$ there.
Combining \eqref{eq:G}, \eqref{eq:mean} and
\eqref{eq:signalW}, by independence we obtain
\[
    \E_\nu[G'\widetilde H_1\ind_{\cL}\lambda_y]\gg s^\kappa B(u).
\]
Primes with $w_p=0$ make no contribution to the sign.
The test function here is $O(s)$ by the uniform bounds.
Transfer by \eqref{eq:uniform} with $b=12$ therefore gives
\begin{equation}\label{eq:real}
      \E_{\mu_0}[(V_+-V_-)\lambda_y]\gg s^\kappa B(u).
\end{equation}
Both count restrictions used in the model hold identically
on the interval. We retain the polynomials themselves there,
so their frequencies can still be controlled.

\section{Exact uniformity on the interval}\label{sec:correction}

We prove that each of $V_\pm$, evaluated on the integers,
is a sum of exponentials $\eph{\alpha n}$ with
\begin{equation}\label{eq:spectrum}
     D<\operatorname{den}(\alpha)\le N^{1/20},
     \qquad
     \text{sum of absolute coefficients}\ \le N^{1/4}.
\end{equation}
The denominator is taken in lowest terms on $\R/\Z$.

\subsect{The upper cutoff}
An occurrence of the variable at $p$ has cost $t_p$,
or $b_0 t_p$ for the bits using $p^{b_0}$.
Thus a monomial of cost $v$ gives a function of period at
most $\exp(Hv)$. Repetitions can be removed since the
variables are binary.
The centred factors in a term of \eqref{eq:anchor}
have total cost $O(T)$ after the cutoff $\chi$.
For \eqref{eq:polycomp}, the costs sum to at most
\[
  \ll_F \sum_{j:a_j\ge1}
         a_j\sqrt{(C_*T/a_j)u\log(e c_F'' C_*s/a_j)}
       \ll_F T\sqrt{C_*\log(2C_*)},
\]
using $a_j=s2^{-j}$ and
$\sum_{j\ge0}2^{-j/2}\sqrt{j+1}<\infty$.
For $G$ the corresponding bound, including the binomial
degrees, is
\[
 \ll_F \sum_{j\ge0}\left(
  2^{-j}(j+1)+
  \sqrt{2^{-j}C_* T(j+1)
               (\log(2 C_* T)+j)}\right)
       \ll_F T\sqrt{C_*\log(2C_*)}.
\]
All implicit constants are independent of $C_*,u,y$.
For $C_*\ge C$ with $C$ sufficiently large, the total cost
is at most $C_*T/20$. This gives the upper denominator
bound since $H C_*T=\log N$.

To check the lower bound in \eqref{eq:spectrum}, retain
the centred factors before expanding into exponentials.
For each nonzero term the primes in $S$ occur nowhere
else in that term. Every frequency for the centred factor
at $p\in S$ has reduced denominator $p$. Adding the
other frequencies cannot remove that prime, by coprimality.
Since $\ell(S)>T$ this proves the lower bound.

\subsect{A coefficient bound}
Now write the polynomial on the binary cube in multilinear
form. A monomial support $R$ has a distinct associated
squarefree integer $\prod_{p\in R}p\le N^{1/20}$. Its
coefficient is the alternating sum of the values of the
polynomial on binary vectors supported on subsets of $R$.
These vectors satisfy the count bounds by \eqref{eq:K}.
Thus the coefficient is $O(s 2^{|R|})\ll s N^{1/20}$
by \eqref{eq:positive}. There are at most $N^{1/20}$
supports and a monomial on the integers is bounded by
one and periodic of period at most $N^{1/20}$. Its
Fourier coefficients sum in absolute value to at most
that period. This proves \eqref{eq:spectrum}. The two
denominator arguments are compatible by uniqueness of the
finite Fourier expansion on a common period.

\subsect{Adjusting the low frequencies}
Choose a sufficiently small fixed $c_7>0$ and let
$\eta=c_7\min(1,L/s)$. The functions $1+\eta V_\pm$
lie between $1/2$ and $3L/4$ if $L<\infty$, and have
upper bound $O(s)$ in all cases. Let $\mathcal F$ consist
of the rational points of denominator at most $D$, including
zero. We seek mean one and zero coefficient at each nonzero
point of $\mathcal F$ for the inner product on the interval
using $\mu_0$.

The Gram matrix of the exponentials on $\mathcal F$
differs from the identity by $O(D^4/N)$ in maximum absolute
row sum. Indeed $|\mathcal F|\ll D^2$, two distinct
frequencies have distance at least $1/D^2$, and the
normalized geometric sum at distance $v>0$ from zero is
$O(1/(Nv))$. The inverse thus has bounded row sums.
The residuals for $1+\eta V_\pm$ against the prescribed
coefficients are
\[
              \ll D/N+N^{1/4}D N^{1/20}/N\le N^{-1/2}
\]
for large $N$, by \eqref{eq:spectrum} and separation of
the two denominator ranges. Hence adding a polynomial
on $\mathcal F$ of supremum $O(D^2N^{-1/2})$ corrects
all coefficients exactly. It is real by conjugate symmetry.
This cost is $o(B(u))$ since $\log N\ge C H T$.

The resulting densities give strictly positive probabilities
with respect to $\mu_0$, bounded by $L$ when finite, and
\eqref{eq:class} holds by Fourier inversion. By \eqref{eq:real}
the two mean signs differ by $\gg s^{\kappa-1}\min(L,s)B(u)$.
At least one is at distance at least half this much from
the reference mean. This works for both choices
of sign in Section~\ref{sec:sign} and proves all lower
bounds of
Theorem~\ref{th:main}.

\begin{proof}[Proof of Corollary~\ref{cor:sets}]
Take the law $\mu$ just obtained with large sign discrepancy.
It has density $O(\min(L,s))$. For a small enough fixed
$c>0$ put $M=cN/\min(L,s)$ and select each $n$ independently
with probability $M\mu(n)$. The cardinality, the sum of
the signs and each residue count have expectations given
by $M$ times the corresponding mean under $\mu$.
Each variance is at most $M$. By Chebyshev's inequality
and a union bound the probability of any error exceeding
$M D^{-a}$ is $O(D^{2+2a}/M)$, less than one for sufficiently
large $C$. Normalize by the actual cardinality and use
$D^{-a}=o(B(u))$.
\end{proof}

\Needspace{10\baselineskip}
\subsect{Assistance and verification}
OpenAI Codex (GPT-6) provided substantial assistance with the
mathematical investigation, proofs, writing, literature search,
programming and internal reviews.
No part is claimed to have been verified and understood by a human.
The file \texttt{Saddle.lean} proves the telescoping of a nonempty
tail in \eqref{eq:front} (\texttt{Saddle.boundary\_tail}) and
the finite identities for agreement at the prescribed level and
the change in parity in \eqref{eq:star}
(\texttt{exact\_at\_level} and \texttt{parity\_change}).
It uses Lean~4.35.0 and Mathlib
\href{https://github.com/leanprover-community/mathlib4/tree/56a005855ea17e0b0958f73ec801ae140b0a1679}{\texttt{56a005855ea1}}.
The program \texttt{saddle\_checks.py} tests finite examples
of the identities, the cutoffs and the residue correction.
The analytic estimates and the main theorems have not been
formalized.

\Needspace{11\baselineskip}

\end{document}